\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{xcolor}
\definecolor{proofblue}{RGB}{18,72,122}
\usepackage{tikz}
\usepackage{float}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Curves of Genus at Most One on the Perfect Cuboid Surface},pdfauthor={Shuma Sato}}
\allowdisplaybreaks[2]
\newcommand{\B}{\mathbb{B}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\SU}{\mathrm{SU}}
\title{Curves of Genus at Most One\\on the Perfect Cuboid Surface}
\author{Shuma Sato}
\date{December 10, 2026 \quad Revised December 16, 2026}
\begin{document}
\maketitle

\begin{abstract}
The surface $\bar S\subset\PP^6$ parametrizing cuboids is a complete intersection of four quadrics with $48$ nodes. Stoll and Testa asked whether van Luijk's $32$ conics and $60$ curves of genus one are all the curves of geometric genus at most one on $\bar S$. We answer this question affirmatively. Squaring the seven coordinates maps $\bar S$ onto a plane, and the branch data form a ball-quotient orbifold found by Uluda\u{g}. We identify the corresponding lattice for $\bar S$ as an explicit congruence subgroup of level $4$ and index $1536$ in $\PU(2,1;\Z[i])$. The orbifold boundary divisor of this uniformization, with coefficient one along the exceptional curves and one half along the conics, is $\Q$-linearly equivalent to twice the canonical class. A Gauss--Bonnet argument then shows that no curve outside the boundary has genus zero, and that every curve of genus one is totally geodesic and crosses the conics orthogonally. The image of such a curve in the plane has degree equal to minus its orbifold Euler number. Counting its intersections with the seven branch lines leaves only van Luijk's curves. As Stoll and Testa observed, the classification gives finiteness of perfect cuboids up to scaling under the Bombieri--Lang conjecture. We give a single equation of least possible degree, $19$, for the union of the $92$ curves on $\bar S$. This identifies the geometric open set in the strong Bombieri--Lang statement of OpenAI's December 2026 preprint. A \href{https://github.com/aomussi/perfect-cuboid-lean/tree/v1.0.0}{\textcolor{proofblue}{Lean~4 formalization}} covers the uniformization, the classification and the conditional finiteness argument.

\end{abstract}

\section{Introduction}

A perfect cuboid is a rectangular box whose edges, face diagonals and body diagonal all have integer length. Whether one exists is a classical open problem. The edges $a_1,a_2,a_3$, the face diagonals $b_1,b_2,b_3$ and the body diagonal $c$ satisfy
\begin{equation}\label{eq:cuboid}
a_2^2+a_3^2=b_1^2,\qquad a_1^2+a_3^2=b_2^2,\qquad a_1^2+a_2^2=b_3^2,\qquad a_1^2+a_2^2+a_3^2=c^2 .
\end{equation}
These equations define a surface $\bar S\subset\PP^6$. It has $48$ nodes, and its minimal resolution $S$ is a minimal surface of general type with $K_S^2=16$, $e(S)=80$, $p_g=7$ and $q=0$ [17, 14]. A point of $\bar S$ is \emph{nondegenerate} if all seven coordinates are nonzero. We keep the edges ordered. Perfect cuboids up to scaling correspond to nondegenerate rational points up to sign changes.

Van Luijk found $32$ conics and $60$ curves of geometric genus one on $\bar S$ [17]. Together with the $48$ exceptional curves of $S\to\bar S$ they form a set $\mathcal G$ of $140$ curves on $S$. Stoll and Testa proved that $\mathcal G$ generates the Picard group of $S$ and asked whether every curve of geometric genus at most one on $S$ belongs to $\mathcal G$ [14, Question~7.5]. Earlier work bounds how such curves meet the nodes. Any rational curve other than the known conics passes through at least $7$ nodes spanning $\PP^6$ [4], and its strict transform $C$ satisfies $C\cdot E\ge 8$ [7, 14]. A curve of genus one satisfies $C\cdot E\ge4$ [14, Lemma~7.7]. Unibranch rational curves have degree at most $176$ [6, 14].

Write $E\subset S$ for the union of the $48$ exceptional curves and $L\subset S$ for the union of the strict transforms of the $32$ conics. These conics are exactly the components of the hyperplane sections $a_1a_2a_3c=0$.

Let $H=\mathrm{diag}(1,1,-1)$ on $\Z[i]^3$, let $\B^2=\{[z]\in\PP^2(\C):z^*Hz<0\}$ and put $\Gamma_1=\PU(H;\Z[i])$, the group of unitary matrices with entries in $\Z[i]$ modulo the scalars $\{\pm1,\pm i\}$. For $n\ge1$ let $\pi_n$ denote reduction modulo $n$ followed by division by the scalar units. The image $G_2=\pi_2(\Gamma_1)$ has order $48$ and a center of order $2$. Let $\Gamma_{P}=\pi_2^{-1}(Z(G_2))$, a normal subgroup of index $24$. Put $G_4=\pi_4(\Gamma_1)$ and $K_4=\pi_4(\Gamma_P)$, let $F$ be the subgroup of $K_4$ generated by squares, and set
\[
\Lambda=\pi_4^{-1}(F)\subset\Gamma_1 .
\]
Section~\ref{sec:ball} shows that $|K_4|=512$ and $|F|=8$, so $[\Gamma_1:\Lambda]=1536$.

\textbf{Theorem 1 (Uniformization).} The surface $S\setminus E$, with orbifold weight $2$ along $L$, is isomorphic as an orbifold to $\B^2/\Lambda$. Under this isomorphism $\bar S$ is the Baily--Borel compactification and the nodes are the cusps. The deck group $\Gamma_1/\Lambda$ acts on $\bar S$ as its full automorphism group, of order $1536$.

\textbf{Theorem 2 (Curves of genus at most one).} Every irreducible curve of geometric genus at most one on $\bar S_{\C}$ is one of the following $92$ curves:
\begin{enumerate}
\item the $32$ conics contained in the hyperplanes $a_1a_2a_3c=0$;
\item the $12$ curves of degree $4$ and genus one in the hyperplanes $b_k=0$;
\item the $48$ curves of degree $4$ and genus one in the hyperplanes $a_j=\pm a_k$ for $j\ne k$ and $a_j=\pm ic$.
\end{enumerate}
In particular $\bar S_\C$ contains no rational curve other than the $32$ conics. Hence every curve of geometric genus at most one on $S$ belongs to $\mathcal G$, which answers [14, Question~7.5] affirmatively.

\textbf{Corollary 3 (Conditional finiteness).} Assume the Bombieri--Lang conjecture [13] for $S$ over a number field $K$ with $\sqrt2\notin K$ and $i\notin K$. Then $\bar S$ has only finitely many nondegenerate $K$-points. In particular, for $K=\Q$, there are only finitely many perfect cuboids up to scaling.

Stoll and Testa already observed that a positive answer to their question yields the case $K=\Q$ of Corollary~3 [14, end of Section~7], and Kani made the same remark [11]. For this particular surface, finiteness also implies the required non-density. Write $\bar S^{\circ}$ for the open set on which all seven coordinates are nonzero.

\textbf{Corollary 4 (Non-density criterion).} Let $K$ be a number field containing neither $\sqrt 2$ nor $i$. Then
\[
 S(K)\text{ is not Zariski dense in }S
 \quad\Longleftrightarrow\quad
 \bar S^\circ(K)\text{ is finite}.
\]
Over $\Q$ these conditions are equivalent to finiteness of the ordered primitive perfect cuboids.

Alp\"oge announced results on Vojta's conjecture and Bombieri--Lang [1]. After the first version of this paper, OpenAI released a preprint [18] whose Theorem~C(i) concerns the complement of a geometric exceptional set. We state the application separately so that its precise input is clear. Theorems~1 and~2 and Corollaries~3 and~4 use neither announcement nor preprint.

\textbf{Corollary 5 (Application of [18, Theorem C(i)]).} Assume the strong Bombieri--Lang statement in [18, Theorem~C(i)]. For every finitely generated field $K$ of characteristic zero containing neither $\sqrt2$ nor $i$, the set $\bar S^\circ(K)$ is finite.

The role of Theorem~2 here is to identify the exceptional set, including its equation over $\Q$. We give this equation in Section~\ref{sec:proof}. Neither finiteness statement decides whether a perfect cuboid exists.

\textbf{Method.} The sign changes of the seven coordinates form a group $(\Z/2)^6$. The quotient map $\bar S\to\PP^2$ is $(a_1:\dots:c)\mapsto(a_1^2:a_2^2:a_3^2)$. Its branch locus is a complete quadrilateral together with its three diagonals. With weight $4$ on the four lines and weight $2$ on the diagonals, this plane orbifold is a ball quotient. Uluda\u{g} proved this as part of a tower of coverings [16, proof of Theorem~1], and Holzapfel and Petkova identified it with a congruence quotient of the Gaussian Picard modular group [10, Section~5]. Theorem~1 is the $(\Z/2)^6$ cover of this orbifold, with the lattice made explicit.

The second ingredient is the relation
\[
D=E+\tfrac12L\sim_\Q2K_S
\]
of Lemma~2.1. Let $C\not\subset E\cup L$ be a curve whose normalization $\hat C$ has genus $g$. We restrict the complete K\"ahler--Einstein metric to $\hat C$, normalized to curvature $-1$ on complex geodesics. Its area is governed by the log canonical class $K_S+D\sim_\Q3K_S$ and equals $4\pi K_S\cdot C$. By the Gauss equation the curvature on $\hat C$ is at most $-1$. So the Gauss--Bonnet formula bounds the area by $2\pi(2g-2)$ plus $2\pi$ times a sum of local terms at the points over $E$ and $L$. Each local term is at most the local intersection multiplicity with $D$. This gives
\[
2K_S\cdot C\le2g-2+D\cdot C .
\]
Since $D\cdot C=2K_S\cdot C$, the intersection terms cancel, and $g\ge1$. If $g=1$, every inequality is an equality. Then $C$ is totally geodesic, and it meets $E$ and $L$ transversally. The same mechanism gives the curve inequalities of Bakker and Tsimerman for toroidal compactifications [2]. Here the orbifold divisor $L$ and the exact relation $D\sim_\Q2K_S$ make the inequality sharp.

A curve of genus one is therefore the image of a complex geodesic $\B^1_v$, and the equality case also forces it to cross the conics orthogonally. We push such a curve down to the plane. If $\B^1_v$ is a mirror, the image of $C$ is a diagonal. Otherwise, let $G_v$ be the stabilizer of $\B^1_v$ in $\Gamma_P$, and let $\delta$ be the degree of the image $C'$ of $C$ in $\PP^2$. Then
\[
\delta=-e_{\rm orb}(\B^1_v/G_v),
\]
and the right side is a sum of contributions from the genus, the cusps and the cone points of $\B^1_v/G_v$. These cusps and cone points, together with the points where $\B^1_v$ crosses a mirror of type A non-orthogonally, determine how $C'$ meets the seven lines of $\Delta$ (Table~\ref{tab:branches}). Comparing the two descriptions bounds $\delta$ by two. A conic is ruled out by a tangency condition. The only possible images are the three diagonals, which are images of mirrors, and the six lines that join a triple point of the arrangement to the opposite double point (Figure~\ref{fig:six}). Their preimages are the $60$ known curves.

\textbf{Organization.} Section~\ref{sec:surface} describes the surface, its boundary curves and the sign quotient. Section~\ref{sec:ball} identifies the lattice and proves Theorem~1. Section~\ref{sec:GB} proves the Gauss--Bonnet inequality, which excludes rational curves outside $E\cup L$. Section~\ref{sec:tg} determines the plane images of curves of genus one, and Section~\ref{sec:proof} proves Theorem~2 and Corollaries~3--5. Section~\ref{sec:formal} describes the Lean proofs. The appendix records the separate computations.

\textbf{Related work.} Freitag and Salvati Manni parametrized $\bar S$ by theta functions and realized it as a quotient of a product of two modular curves of level $8$ [6]. Stoll and Testa describe the surface as a modular surface of this kind [14, Section~4]. Beauville related it to the Schoen surface [3]. Holzapfel pointed to a Picard modular approach to cuboid problems through a Kummer surface of $E\times E$ with $E=\C/\Z[i]$ [9]. We found no earlier statement that $\bar S$ itself is a Picard modular surface.

\section{The cuboid surface and its sign quotient}\label{sec:surface}

The nodes of $\bar S$ fall into two types. The $24$ nodes of type A have $a_j=a_k=0$ for some $j\ne k$, for example $(0:0:1:1:1:0:1)$. The $24$ nodes of type B have $a_k=c=0$ and $a_j=\pm i a_l$, for example $(1:i:0:i:1:0:0)$. Each hyperplane $a_j=0$ meets $\bar S$ in eight conics, and so does $c=0$. This gives the $32$ conics.

\textbf{Lemma 2.1 (Boundary configuration).}
\begin{enumerate}
\item The components $L_1,\dots,L_{32}$ of $L$ are smooth rational curves with $L_i^2=-4$, and they are pairwise disjoint on $S$.
\item Each exceptional curve $E_p$ meets exactly four components of $L$, transversally and at four points of cross-ratio $-1$. Each $L_i$ meets exactly six exceptional curves.
\item $\operatorname{div}_S(a_1a_2a_3c)=L+2E$. Hence $D:=E+\tfrac12L\sim_\Q 2K_S$ and $K_S+D\sim_\Q3K_S$.
\item The orbifold Euler number of $(S\setminus E,\tfrac12L)$ is $48$, and $(K_S+D)^2=144=3\cdot48$.
\end{enumerate}

\emph{Proof.} Two conics on $\bar S$ meet only at nodes, which can be checked over $\Q(i)$ from their equations. At the type A node $(0:0:1:1:1:0:1)$ the tangent cone is $x_1^2+x_2^2=y_3^2$ in the coordinates $(a_1,a_2,b_3)$, and the four conics through it have tangent directions $t\in\{0,\infty,1,-1\}$ on $E_p\cong\PP^1$. At the type B node $(1:i:0:i:1:0:0)$ the tangent cone is $u^2+v^2=w^2$, and the directions are $t\in\{1,-1,i,-i\}$. Both quadruples have cross-ratio $-1$, so the conics separate on $S$ and meet $E_p$ transversally. Adjunction with $K_S\cdot L_i=2$ gives $L_i^2=-4$. Exactly two of $a_1,a_2,a_3,c$ vanish at each node. Each of them restricts to a nonzero linear form on the Zariski tangent space at the node, so it vanishes to order one along $E_p$. This gives the multiplicity $2$ in (3). Other linear forms can vanish to higher order: at the type A node above, $b_1-a_3$ vanishes on the tangent space. The section $a_1a_2a_3c$ of the pullback of $\mathcal O(4)$, which is $4K_S$, then gives $L+2E\sim4K_S$. For (4), $e(S\setminus(E\cup L))=80-48\cdot2-32\cdot2+192=112$, and each $L_i\setminus E$ is $\PP^1$ minus six points. Hence $e_{\rm orb}=112+\tfrac12\cdot32\cdot(2-6)=48$. $\square$

\textbf{The sign quotient.} Let $W\cong(\Z/2)^6$ be the group of sign changes of the seven coordinates modulo $-1$. The map
\[
\phi:\bar S\to\PP^2,\qquad (a_1:\dots:c)\mapsto(x:y:z)=(a_1^2:a_2^2:a_3^2)
\]
is the quotient by $W$. Indeed $b_1^2=y+z$, $b_2^2=x+z$, $b_3^2=x+y$ and $c^2=x+y+z$, so the generic fiber is a free $W$-orbit and $\deg\phi=64$. The sign change of one coordinate fixes the corresponding hyperplane section. Put
\begin{gather*}
\ell_1=\{x=0\},\quad \ell_2=\{y=0\},\quad \ell_3=\{z=0\},\quad \ell_4=\{x+y+z=0\},\\
m_1=\{y+z=0\},\quad m_2=\{x+z=0\},\quad m_3=\{x+y=0\}.
\end{gather*}
The lines $\ell_1,\dots,\ell_4$ form a complete quadrilateral and $m_1,m_2,m_3$ are its diagonals (Figure~\ref{fig:arrangement}). Define the plane orbifold
\[
\Delta=\tfrac34(\ell_1+\ell_2+\ell_3+\ell_4)+\tfrac12(m_1+m_2+m_3),
\]
with weight $4$ on each $\ell_i$ and weight $2$ on each $m_j$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62,line cap=round]
\begin{scope}\clip (-4.353,-5.276) rectangle (5.324,2.639);
\draw[thick,black] (-4.353,2.022) -- (5.324,-0.192);
\draw[thick,black] (-4.353,2.555) -- (4.394,-5.276);
\draw[thick,black] (-4.353,-2.002) -- (5.324,0.171);
\draw[thick,black] (0.972,-5.276) -- (1.014,2.639);
\draw[densely dashed,black] (-4.353,2.303) -- (5.324,-3.313);
\draw[densely dashed,black] (-3.873,-5.276) -- (5.324,0.493);
\draw[densely dashed,black] (-3.144,-5.276) -- (2.263,2.639);
\fill (-3.553,1.839) circle (3pt);
\fill (4.524,-0.009) circle (3pt);
\fill (1.004,0.796) circle (3pt);
\fill (-0.283,-1.089) circle (3pt);
\fill (0.988,-2.227) circle (3pt);
\fill (0.996,-0.801) circle (3pt);
\filldraw[fill=white,draw=black,thick] (-2.598,-4.476) circle (2.6pt);
\filldraw[fill=white,draw=black,thick] (0.220,-0.351) circle (2.6pt);
\filldraw[fill=white,draw=black,thick] (2.172,-1.484) circle (2.6pt);
\end{scope}
\node[font=\small] at (5.724,-0.192) {$\ell_1$};
\node[font=\small] at (4.394,-5.626) {$\ell_2$};
\node[font=\small] at (-4.753,-2.002) {$\ell_3$};
\node[font=\small] at (0.972,-5.626) {$\ell_4$};
\node[font=\small] at (2.263,2.989) {$m_1$};
\node[font=\small] at (-3.873,-5.626) {$m_2$};
\node[font=\small] at (-4.753,2.303) {$m_3$};
\end{tikzpicture}
\caption{The arrangement of Section~\ref{sec:surface}, drawn in real affine coordinates after a projective change of coordinates. The solid lines are $\ell_1,\dots,\ell_4$, of weight $4$, and the dashed lines are the diagonals $m_1,m_2,m_3$, of weight $2$. The black dots are the six triple points, and the white dots are the three double points.}
\label{fig:arrangement}
\end{figure}

\textbf{Lemma 2.2 (Orbifold covering).} The arrangement has six triple points, each on two lines $\ell_i$ and one diagonal, and three double points $m_j\cap m_k$. The map $\phi$ restricts to a Galois orbifold covering
\[
(\bar S\setminus\{\text{nodes}\},\tfrac12 \bar L)\longrightarrow(\PP^2\setminus T,\Delta),\qquad T=\{\text{triple points}\},
\]
with group $W$. The eight nodes over each triple point are the preimages of that point. Moreover $e_{\rm orb}(\PP^2,\Delta)=3/4$ and $K_{\PP^2}+\Delta\sim_\Q\tfrac32 H$.

\emph{Proof.} The preimage of $\ell_i$ is a hyperplane section $a_i=0$ or $c=0$, that is, eight conics. A general point of such a conic has stabilizer of order $2$ in $W$, so $\phi$ ramifies to order $2$ there. The conics carry weight $2$, so the total weight over $\ell_i$ is $4$. The preimage of $m_j$ is the hyperplane section $b_j=0$, a union of four curves of genus one carrying no orbifold weight. It has ramification $2$, matching weight $2$. Over a double point $m_j\cap m_k$ the stabilizer is generated by the two sign changes of $b_j$ and $b_k$. These act near a smooth point of $\bar S$ as two commuting reflections, and the quotient is smooth with weights $2$ and $2$ on the branch lines. The triple points lie under the nodes: $\ell_1\cap\ell_2\cap m_3$ lies under the type A nodes with $a_1=a_2=0$, and $\ell_3\cap\ell_4\cap m_3$ lies under the type B nodes with $a_3=c=0$. A count of strata gives $e(\PP^2\setminus\textstyle\bigcup)=4$. Each $\ell_i$ minus its three triple points contributes $-1/4$, and each $m_j$ minus two triple points and two double points contributes $-2/2$. The three double points contribute $3\cdot\frac14$. The total is $4-1-3+\frac34=\frac34$, and $64\cdot\frac34=48$ agrees with Lemma~2.1. $\square$

In the coordinates $u=y+z$, $v=x+z$, $w=x+y$, the diagonals become the coordinate lines and the four lines become $\pm u\pm v\pm w=0$. In this form, $(\PP^2,\Delta)$ is the orbifold $C_2(4,4,4,4;2,2,2)$ of Uluda\u{g} [16, Section~3.2] and the ``Uluda\u{g} surface'' of Holzapfel and Petkova [10, Section~5].

\section{The ball quotient structure}\label{sec:ball}

This section identifies the lattice $\Lambda$ and proves Theorem~1. We work mostly with the intermediate group $\Gamma_P$, whose quotient is the plane orbifold of Section~\ref{sec:surface}. The following diagram summarizes the results:
\[
\begin{array}{ccccc}
\Lambda&\overset{64}{\subset}&\Gamma_P&\overset{24}{\subset}&\Gamma_1\\[4pt]
\B^2/\Lambda\cong(S\setminus E,\tfrac12L)&\xrightarrow{\;W\;}&\B^2/\Gamma_P\cong(\PP^2\setminus T,\Delta)&\xrightarrow{\;\Gamma_1/\Gamma_P\;}&\B^2/\Gamma_1 .
\end{array}
\]
The numbers are indices, and the bottom row lists the quotients of $\B^2$ by the groups above them. We first compute the finite groups $G_2$ and $G_4$. Then we determine the torsion of $\Gamma_P$, its mirrors and their intersections, and its cusps and mirror curves. With the area formula of Lemma~3.7, these data identify $\B^2/\Gamma_P$ with the plane orbifold (Proposition~3.8). Theorem~1 then follows from the covering of Lemma~2.2. Sections~\ref{sec:GB} and~\ref{sec:tg} use the stabilizers of points and mirrors (Lemmas~3.3 and~3.4), the structure at the cusps (Lemma~3.5), the area formula and the identification of the plane quotient.

\subsection*{Finite quotients}

\textbf{Proposition 3.1 (Finite group data).} The following hold.
\begin{enumerate}
\item $|G_2|=48$, and $Z(G_2)$ has order $2$. It is generated by the image of the reflection of order $4$ in the norm-one vector $(1,1,1)$.
\item $|G_4|=12288$, $|K_4|=512$, $|F|=8$, and $K_4/F\cong(\Z/2)^6$. Every element of $F$ reduces to the identity modulo $2$.
\end{enumerate}
\emph{Proof.} The computation in Appendix~A.1 produces $12288$ distinct elements of $G_4$, and it computes the data in (1) and (2) inside the group they form. It remains to show $|G_4|\le12288$. Let $M\in\U(H;\Z[i])$ have columns $c_1,c_2,c_3$, and put $h=(1,1,-1)$. For $n=2,4$ the residues of $H(c_j,c_k)$ modulo $n$ and of $H(c_j,c_j)$ modulo $2n$ depend only on $M$ modulo $n$. They are $0$ for $j\ne k$ and $h_j$ for $j=k$.

First let $n=2$. Modulo $1+i$, conjugation and signs act trivially, and $H(c,c)$ is congruent modulo $2$ to the number of coordinates of $c$ not divisible by $1+i$. So the columns reduce to pairwise orthogonal vectors of odd weight in $\mathbb F_2^3$. A vector of weight $3$ is orthogonal to no vector of odd weight, so $M$ reduces to a permutation matrix: $c_j\equiv e_{\sigma(j)}$ modulo $1+i$. Write $c_j\equiv e_{\sigma(j)}+(1+i)z_j$ modulo $2$ with $z_j\in\{0,1\}^3$, and let $z_{j,l}$ be the coordinates of $z_j$. For $j\ne k$ the condition on $H(c_j,c_k)$ reads $z_{k,\sigma(j)}\equiv z_{j,\sigma(k)}$ modulo $2$. Since $|x|^2$ modulo $4$ depends only on $x$ modulo $2$, the condition on $H(c_j,c_j)$ fixes the parity of $\sum_{k\ne j}z_{j,\sigma(k)}$. The three numbers $y_{jk}=z_{j,\sigma(k)}=z_{k,\sigma(j)}$ then satisfy three linear conditions of rank $2$ modulo $2$, so they have at most two solutions. The three entries $z_{j,\sigma(j)}$ are free. Hence at most $6\cdot2\cdot8=96$ matrices occur modulo $2$. The scalars $1$ and $i$ are distinct modulo $2$, so $|G_2|\le48$.

Next let $M\equiv I$ modulo $2$, and write $M\equiv I+2A$ modulo $4$. For $j\ne k$ the condition on $H(c_j,c_k)$ modulo $4$ reads $A_{jk}\equiv A_{kj}$ modulo $2$. The condition on $H(c_j,c_j)$ modulo $8$ reads $\mathrm{Re}\,A_{jj}+\sum_l|A_{lj}|^2\equiv0$ modulo $2$. Since $|x|^2\equiv\mathrm{Re}\,x+\mathrm{Im}\,x$ modulo $2$ for $x\in\Z[i]$, this is $\mathrm{Im}\,A_{jj}\equiv\sum_{l\ne j}|A_{lj}|^2$ modulo $2$, so it fixes the parity of $\mathrm{Im}\,A_{jj}$. So $A$ modulo $2$ is determined by its six entries on or above the diagonal, subject to three parity conditions, which leaves at most $2^{12-3}=2^9$ residues modulo $4$. The scalars $\pm1$ are congruent to $1$ modulo $2$ and distinct modulo $4$. So the kernel of $G_4\to G_2$ has order at most $2^8$, and $|G_4|\le48\cdot256=12288$. This order agrees with the index of the principal congruence subgroup $\Gamma(4)$ computed by Holzapfel [9, Section~7]. $\square$

\subsection*{Reflections, torsion and mirrors}

\textbf{Reflections.} Put $H(x,y)=x_1\bar y_1+x_2\bar y_2-x_3\bar y_3$. Let $w\in\Z[i]^3$ be primitive with $H(w,w)=\pm1$, and let $\zeta\in\{\pm1,\pm i\}$. The map
\[
S_{w,\zeta}(x)=x+(\zeta-1)\,\frac{H(x,w)}{H(w,w)}\,w
\]
lies in $\U(H;\Z[i])$. It fixes $w^\perp$ pointwise and multiplies $w$ by $\zeta$. Put $S_w=S_{w,i}$ and $R_w=S_{w,-1}=S_w^2$. If $H(w,w)=1$, the fixed set of $S_w$ in $\B^2$ is the complex geodesic $\B^1_w=\B^2\cap\PP(w^\perp)$, called the mirror of $w$. If $H(w,w)=-1$, then $[w]\in\B^2$ and $R_w$ acts on the tangent space at $[w]$ as $-1$. Reduction modulo $1+i$ sends every unit to $1$, and $H(w,w)$ is congruent modulo $2$ to the number of coordinates of $w$ not divisible by $1+i$. We say that $w$ with $H(w,w)=1$ is of \emph{type B} if $w\equiv(1,1,1)\bmod(1+i)$, and of \emph{type A} otherwise. A vector of type A has exactly one coordinate not divisible by $1+i$.

\textbf{Lemma 3.2 (Unimodular lattices).}
\begin{enumerate}
\item The primitive isotropic vectors of $\Z[i]^3$ form one orbit under $\U(H;\Z[i])$. Hence $\Gamma_1$ has one cusp.
\item The primitive vectors with $H(w,w)=-1$ form one orbit, that of $e_3$. For such $w$ the lattice $w^\perp$ has an orthonormal basis.
\item The primitive vectors with $H(w,w)=1$ form two orbits, those of $e_1$ and $(1,1,1)$. The lattice $w^\perp$ is odd for type A and even for type B. Here even means $H(x,x)\in2\Z$ for every $x\in w^\perp$.
\end{enumerate}

\emph{Proof.} The lattice $M=\Z[i]^3$ is unimodular of determinant $-1$, and $\Z[i]$ is a principal ideal domain. If $H(w,w)=\pm1$, then $M=\Z[i]w\perp w^\perp$ with $w^\perp$ unimodular of rank $2$. An isometry $w^\perp\to w'^\perp$ extends to an element of $\U(H;\Z[i])$ mapping $w$ to $w'$. So the orbit of $w$ is determined by the isometry class of $w^\perp$.

For (2), $w^\perp$ is positive definite. The form $\mathrm{Re}\,H$ makes $w^\perp$ a positive definite unimodular $\Z$-lattice of rank $4$, because a Hermitian Gram matrix $G$ gives a real Gram matrix of determinant $|\det G|^2$. Such a lattice is isometric to $\Z^4$, so $w^\perp$ contains a vector $u$ with $H(u,u)=1$. Then $w^\perp=\Z[i]u\perp u^\perp$, and $u^\perp$ is generated by a vector of norm $1$.

For (3), $w^\perp$ is indefinite, so its trace form is an indefinite unimodular $\Z$-lattice of rank $4$. By the classification of such lattices it contains an isotropic vector. Hence $w^\perp$ contains a primitive isotropic vector $e$. Unimodularity gives $f\in w^\perp$ with $H(e,f)=1$. The Gram matrix of $(e,f)$ has determinant $-1$, so $e$ and $f$ span $w^\perp$. Replacing $f$ by $f+te$ with $t\in\Z[i]$ changes $H(f,f)$ by $2\,\mathrm{Re}\,t$. So $w^\perp$ is either the even plane with Gram matrix $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ or the odd plane $\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)\cong\langle1\rangle\perp\langle-1\rangle$. For $x\in w^\perp$ we have $H(x,x)\equiv(x_1+x_2+x_3)^2$ and $0=H(x,w)\equiv x_1w_1+x_2w_2+x_3w_3$ modulo $1+i$. If $w$ is of type B, these give $H(x,x)\equiv0$, so $w^\perp$ is even. If $w\equiv e_j\bmod(1+i)$, then $w^\perp$ maps onto $\{x_j\equiv0\}$ modulo $1+i$, because $M=\Z[i]w\perp w^\perp$. So $w^\perp$ contains a vector of odd norm. Thus the two types are the two isometry classes of $w^\perp$, represented by $e_1$ and $(1,1,1)$.

For (1), let $e$ be primitive isotropic and choose $f$ with $H(e,f)=1$. As above we may assume $H(f,f)\in\{0,1\}$. If $H(f,f)=0$, the complement of $\langle e,f\rangle$ is spanned by a vector $g$ with $H(g,g)=1$, and $(e,g,f)$ is the required basis below. If $H(f,f)=1$, the complement of $\langle e,f\rangle$ is spanned by a vector $g$ with $H(g,g)=1$. Then $f'=f+g-e$ is isotropic with $H(e,f')=1$, and $g'=g-e$ is orthogonal to $e$ and $f'$ with $H(g',g')=1$. So every primitive isotropic $e$ is the first vector of a basis $(e,g',f')$ with Gram matrix $\left(\begin{smallmatrix}0&0&1\\0&1&0\\1&0&0\end{smallmatrix}\right)$. Any two such bases differ by an element of $\U(H;\Z[i])$. $\square$

\textbf{Lemma 3.3 (Torsion in $\Gamma_P$).} The nontrivial elements of finite order in $\Gamma_P$ are exactly the following:
\begin{enumerate}
\item $S_w$, $R_w$ and $S_w^3$ for $w$ of type B;
\item $R_w$ for $w$ of type A;
\item $R_n$ for primitive $n$ with $H(n,n)=-1$.
\end{enumerate}

\emph{Proof.} By Proposition~3.1, every element of $\Gamma_P$ is congruent modulo $2$ to $uI$ or to $uS_{(1,1,1)}$ for a unit $u$. All off-diagonal entries of $S_{(1,1,1)}-I=(i-1)\bigl(H(e_k,(1,1,1))\bigr)_{j,k}$ are $\pm(i-1)$.

\emph{The listed elements lie in $\Gamma_P$.} We have $R_w(x)=x-2H(x,w)H(w,w)^{-1}w\equiv x\bmod2$ when $H(w,w)=\pm1$, so $R_w\in\Gamma_P$. By Proposition~3.1(1), $S_{(1,1,1)}\in\Gamma_P$. Since $gS_wg^{-1}=S_{gw}$ and $\Gamma_P$ is normal in $\Gamma_1$, Lemma~3.2(3) gives $S_w\in\Gamma_P$ for every $w$ of type B. On the other hand $S_{e_1}=\mathrm{diag}(i,1,1)$ and $S_{e_3}=\mathrm{diag}(1,1,i)$ are diagonal and not scalar modulo $2$, so neither lies in $\Gamma_P$. By Lemma~3.2, no $S_w$ with $w$ of type A or with $H(w,w)=-1$ lies in $\Gamma_P$.

\emph{There are no others.} The group $\Gamma(4)$ is torsion free, because an element of finite order congruent to $I$ modulo $(1+i)^3$ is trivial. It is contained in $\Gamma_P$. Hence an element $\gamma\in\Gamma_P$ of finite order maps injectively into $K_4$, and its order divides $|K_4|=512$. A lift $\tilde\gamma\in\U(H;\Z[i])$ therefore has eigenvalues of $2$-power order, each of degree at most $3$ over $\Q(i)$. So they lie in $\mu_8$.

Suppose first that all eigenvalues lie in $\Q(i)$ and two of them coincide. Then $\tilde\gamma=\alpha\,(I+(\zeta-1)P)$ with $\alpha,\zeta\in\mu_4$, $\zeta\ne1$, where $P(x)=H(x,w)H(w,w)^{-1}w$ for a primitive $w$. The entries $w_j\bar w_kh_k$ generate the unit ideal, so integrality forces $H(w,w)\mid\zeta-1$. Hence $H(w,w)=\pm1$, or $\zeta=-1$ and $H(w,w)=\pm2$. In the second case $\tilde\gamma\equiv\alpha(I+w\bar w^{\,t}H)$ modulo $1+i$. This is not scalar, since $w\not\equiv0\bmod(1+i)$. But both $uI$ and $uS_{(1,1,1)}$ are scalar modulo $1+i$. So $H(w,w)=\pm1$, and $\gamma$ is one of the elements treated above.

Otherwise, after multiplying $\tilde\gamma$ by a unit, its characteristic polynomial is $(x-1)(x^2+1)$ when the three eigenvalues are distinct elements of $\mu_4$. It is $(x-a)(x^2-b)$ with $a\in\mu_4$ and $b=\pm i$ when an eigenvalue lies in $\mu_8\setminus\mu_4$, since then its conjugate over $\Q(i)$, namely its negative, is also an eigenvalue. The reduction of $\tilde\gamma$ modulo $4$ would have the same characteristic polynomial modulo $4$. No element of $K_4$, multiplied by any unit, has either characteristic polynomial modulo $4$ (Appendix~A.2). $\square$

\textbf{Lemma 3.4 (Mirrors).}
\begin{enumerate}
\item Two distinct mirrors $\B^1_w$ and $\B^1_{w'}$ meet in $\B^2$ if and only if $H(w,w')=0$. They then meet in the single point $[n]$, where $n$ spans $\langle w,w'\rangle^\perp$ and $H(n,n)=-1$.
\item A mirror of type B meets no other mirror and contains no point $[n]$ with $H(n,n)=-1$.
\item Let $H(n,n)=-1$ and let $u_1,u_2$ be an orthonormal basis of $n^\perp$. Then $u_1,u_2$ are of type A, and the stabilizer of $[n]$ in $\Gamma_P$ is $\{1,R_{u_1},R_{u_2},R_n\}\cong(\Z/2)^2$.
\item The pointwise stabilizer in $\Gamma_P$ of a mirror $\B^1_w$ is $\langle S_w\rangle\cong\Z/4$ if $w$ is of type B, and $\langle R_w\rangle\cong\Z/2$ if $w$ is of type A.
\end{enumerate}
Consequently the stabilizer in $\Gamma_P$ of every point of $\B^2$ is generated by complex reflections. Hence $|\B^2/\Gamma_P|$ is a smooth surface, and the branch divisor of $\B^2\to\B^2/\Gamma_P$ is the image of the mirrors, with weight $4$ along type B and weight $2$ along type A.

\emph{Proof.} (1) The mirrors meet in $\B^2$ if and only if $\langle w,w'\rangle$ is positive definite, that is, $|H(w,w')|^2<1$. Since $H(w,w')\in\Z[i]$, this means $H(w,w')=0$. Then $\langle w,w'\rangle$ is unimodular, and its complement is spanned by a vector $n$ with $H(n,n)=-1$. (2) A point $[n]$ on $\B^1_w$ with $H(n,n)=-1$ gives a vector of odd norm in the even lattice $w^\perp$. Together with (1) this proves (2). (3) The vectors of norm $1$ in $n^\perp\cong\langle1\rangle\perp\langle1\rangle$ are the unit multiples of $u_1$ and $u_2$. Their complements contain $n$, which has odd norm, so they are of type A. The stabilizer of $[n]$ is finite, so by Lemma~3.3 it consists of reflections whose fixed set contains $[n]$. By (2) these are $R_{u_1}$, $R_{u_2}$ and $R_n=-R_{u_1}R_{u_2}$. (4) The pointwise stabilizer of $\B^1_w$ in $\Gamma_P$ fixes a point of $\B^2$, so it is finite. By Lemma~3.3 its nontrivial elements are reflections with mirror $\B^1_w$, and Lemma~3.3 says which of them lie in $\Gamma_P$. The final assertion follows from Lemma~3.3, (3), (4) and the theorem of Chevalley and Shephard--Todd. $\square$

\subsection*{Cusps and mirror curves}

\textbf{Lemma 3.5 (Cusps of $\Gamma_P$).} The group $\Gamma_P$ has six cusps. Let $Y$ be the toroidal compactification of $\B^2/\Gamma_P$ and $B_c\subset Y$ the boundary curve over a cusp $c$. Then the following hold.
\begin{enumerate}
\item $Y$ is smooth along $B_c$, $B_c\cong\PP^1$ and $B_c^2=-1$.
\item The closures of the mirrors through $c$ meet $B_c$ transversally in exactly three points, two of type B and one of type A. Distinct branches meet $B_c$ in distinct points.
\end{enumerate}

\emph{Proof.} By Lemma~3.2(1) we may take $c=[e]$ with $e=(1,0,1)$. We use the basis $e$, $g=(-1,1,-1)$, $f=(0,1,-1)$ with Gram matrix $\left(\begin{smallmatrix}0&0&1\\0&1&0\\1&0&0\end{smallmatrix}\right)$. In this basis the stabilizer $P$ of $[e]$ in $\Gamma_1$ consists of upper triangular matrices. Every element of $P$ is $\mathrm{diag}(1,\beta,1)$ with $\beta\in\mu_4$ times a unipotent element
\[
N(\xi,s)=\begin{pmatrix}1&-\bar\xi&s\\0&1&\xi\\0&0&1\end{pmatrix},\qquad \xi,s\in\Z[i],\quad 2\,\mathrm{Re}\,s=-|\xi|^2 .
\]
In particular $\xi\in(1+i)\Z[i]$. The unipotent elements form a group $N(\Z)$ generated by $N(1+i,-1)$, $N(-1+i,-1)$ and $N(0,i)$. So $P$ is generated by these and $D=\mathrm{diag}(1,i,1)$. A computation with these four generators (Appendix~A.3) shows the following.
\begin{enumerate}
\item[(a)] The image of $P$ in $\Gamma_1/\Gamma_P$, a group of order $24$, has order $4$. Since $\Gamma_1$ has one cusp, $\Gamma_P$ has $24/4=6$ cusps.
\item[(b)] The elements $N(\xi,s)$ of $N_P=N(\Z)\cap\Gamma_P$ have $\xi\in2\Z[i]$, and every $\xi\in2\Z[i]$ occurs. The center of $N_P$ is generated by $N(0,2i)$.
\end{enumerate}
Write points of $\B^2$ as $x=x_ee+x_gg+f$ with $2\,\mathrm{Re}\,x_e+|x_g|^2<0$. The element $N(\xi,s)$ translates $x_g$ by $\xi$, and $\mathrm{diag}(1,\beta,1)$ multiplies $x_g$ by $\beta$. The quotient of a horoball by $N_P$, completed along the boundary, is a disc bundle over $E'=\C/2\Z[i]$. The commutator of $N(2,\cdot)$ and $N(2i,\cdot)$ is $N(0,\pm8i)=N(0,2i)^{\pm4}$, so $E'^2=-4$. Near a point of $E'$, the function $q=\exp(\pi x_e)$ is a normal coordinate.

For $a\in\Z[i]$ put $w_a=ae+g=(a-1,1,a-1)$. Then $H(w_a,w_a)=1$, $e\in w_a^\perp$, and the mirror of $w_a$ is the vertical line $\{x_g=-\bar a\}$. Every mirror through $c$ has this form, because $e\in w^\perp$ and $H(w,w)=1$ force $w$ to be a unit multiple of some $w_a$. The vector $w_a$ is of type B if $a\in(1+i)\Z[i]$ and of type A otherwise. By Lemma~3.3, $S_{w_a}\in\Gamma_P$ in the first case and $R_{w_a}\in\Gamma_P$ in the second. This reflection acts by $x_g\mapsto\zeta(x_g+\bar a)-\bar a$ with $\zeta=i$ or $-1$ respectively, and it fixes $x_e$ on its mirror. In particular $S_{w_0}$ fixes $c$ and rotates $x_g$ by $i$. The image $R$ of $P\cap\Gamma_P$ in $P/N(\Z)\cong\mu_4$ is therefore all of $\mu_4$, and $R$ acts on $E'$ as the group generated by $z\mapsto iz$. Modulo $2\Z[i]$, the fixed points of $z\mapsto iz$ are $0$ and $1+i$. Those of $z\mapsto-z$ are $0,1,i,1+i$, and $z\mapsto iz$ exchanges $1$ and $i$. Each of these points is the foot of a mirror: $0$ and $1+i$ of type B, and $1$ and $i$ of type A. At such a point $z_0$ the stabilizer in $(P\cap\Gamma_P)/Z(N_P)$ is generated by the corresponding reflection. That reflection fixes the point $(x_g,q)=(z_0,0)$, and its linear part there is $\mathrm{diag}(\zeta,1)$ in the coordinates $(x_g-z_0,q)$. Hence $Y$ is smooth along $B_c=E'/R$, and $B_c\cong\PP^1$ with orbifold points of orders $4,4,2$. The map $E'\to B_c$ is unramified in the normal direction, so $B_c^2=E'^2/4=-1$. Each vertical mirror meets $E'$ transversally at its foot, and two vertical mirrors give the same branch in $Y$ exactly when $P\cap\Gamma_P$ maps one to the other. This proves (2). $\square$

\textbf{Lemma 3.6 (Mirror curves).} Let $G_w$ be the image of $\mathrm{Stab}_{\Gamma_P}(\C w)$ in $\PU(w^\perp)$.
\begin{enumerate}
\item If $w$ is of type B, $\B^1_w/G_w$ is $\PP^1$ minus three points, with no orbifold points.
\item If $w$ is of type A, $\B^1_w/G_w$ is $\PP^1$ minus two points, with two orbifold points of order $2$.
\end{enumerate}

\emph{Proof.} By Lemma~3.2(3) we may take $w=(1,1,1)$ or $w=e_1$. For $w=(1,1,1)$, the vectors $u_1=(1,0,1)$ and $u_2=(0,i,i)$ form a $\Z[i]$-basis of $w^\perp$ with Gram matrix $\left(\begin{smallmatrix}0&i\\-i&0\end{smallmatrix}\right)$. For this form every $M\in\SU(w^\perp)$ satisfies $\bar M=M$, so in this basis $\SU(w^\perp;\Z[i])=\mathrm{SL}_2(\Z)$. For $w=e_1$ we use $u_1=e_2+e_3$ and $u_2=i(e_2-e_3)$, and $\SU(e_1^\perp;\Z[i])$ becomes a subgroup of index $3$ of $\mathrm{SL}_2(\Z)$. A computation modulo $4$ (Appendix~A.4) shows that every element of $\mathrm{Stab}_{\Gamma_P}(\C w)$, normalized to fix $w$, has determinant $\pm1$. Such an element restricts to $w^\perp$ as $\alpha M$ with $\alpha\in\mu_4$ and $M\in\SU(w^\perp;\Z[i])$. So $G_w$ is a subgroup of $\mathrm{PSL}_2(\Z)$, and coset enumeration (Appendix~A.4) gives the following. For type B the index is $6$, with $3$ cusps, no elliptic points and genus $0$. For type A the index is $6$, with $2$ cusps, $2$ elliptic points of order $2$, none of order $3$, and genus $0$. $\square$

By Lemma~3.4, the elliptic points in (2) are the points $[n]$ where an orthogonal mirror of type A crosses $\B^1_w$.

\subsection*{The area formula}

\textbf{The K\"ahler--Einstein form.} On $\B^2$ put
\[
\omega_B=-3\,i\partial\bar\partial\log\bigl(-z^*Hz\bigr),\qquad \mathrm{Ric}(\omega_B)=-\omega_B .
\]
It does not depend on the vector $z$ chosen to represent a point, and it is invariant under $\PU(H)$. The metric $\frac23\omega_B$ has constant holomorphic sectional curvature $-1$, and its restriction to a complex geodesic is the hyperbolic metric of curvature $-1$. For a subgroup $\Gamma$ of finite index in $\Gamma_1$ we write $\omega$ for the form induced on $\B^2/\Gamma$. In an orbifold chart it is a smooth K\"ahler form. In the coordinates of Lemma~3.5 take $z=x_ee+x_gg+f$. Then $-z^*Hz=\rho$ with $\rho=-2\,\mathrm{Re}\,x_e-|x_g|^2$, and a direct computation gives $\omega^2=c\,\rho^{-3}\,|dx_e\wedge dx_g|^2$ with a constant $c>0$.

\textbf{Lemma 3.7 (Area).} Let $\Gamma\subset\Gamma_P$ be a subgroup of finite index, and let $Y$ be the toroidal compactification of $\B^2/\Gamma$, with boundary $B$. Assume the following.
\begin{enumerate}
\item[(a)] The stabilizer in $\Gamma$ of every point of $\B^2$ is generated by complex reflections.
\item[(b)] Let $c$ be a cusp of $\Gamma$. Move it to $[e]$ by an element of $\Gamma_1$ (Lemma~3.2(1)), and use the coordinates of Lemma~3.5. Let $P_c$ be the stabilizer of $[e]$ in the conjugated group, and $Z_c$ the center of its unipotent part. Then for every $z_0\in\C$, the stabilizer of $z_0$ in $P_c/Z_c$, acting on the coordinate $x_g$, is trivial or generated by one complex reflection.
\end{enumerate}
For each mirror whose pointwise stabilizer in $\Gamma$ is nontrivial, let $D$ be the closure in $Y$ of its image and $m_D$ the order of that stabilizer, and put $\Delta_Y=\sum_D(1-\frac1{m_D})D$. Let $C\subset Y$ be an irreducible curve with $C\not\subset B$, and let $\nu:\hat C\to C$ be its normalization. Then
\[
\tfrac1{2\pi}\int_{\hat C}\nu^*\omega=(K_Y+\Delta_Y+B)\cdot C .
\]
If $C$ is a component of $\Delta_Y$, then $\nu^*\omega$ is computed in the orbifold charts, where $\omega$ is smooth.

\emph{Proof.} \emph{Local coordinates.} Let $x\in\B^2$. Its stabilizer $\Gamma_x$ is finite and acts linearly in suitable coordinates centered at $x$. By (a) and Lemma~3.4, $\Gamma_x$ is trivial, or generated by one complex reflection, or equal to $\{1,R_{u_1},R_{u_2},R_n\}$, whose two mirrors are orthogonal. So there are coordinates $(s_1,s_2)$ centered at $x$ in which $\Gamma_x$ is generated by the maps $s_j\mapsto\zeta_js_j$, where $\zeta_j$ has order $m_j\in\{1,2,4\}$. Then $v_j=s_j^{m_j}$ are coordinates on $Y$ near the image of $x$, and there $\Delta_Y=\sum_j(1-\frac1{m_j})\{v_j=0\}$.

Let $y\in B$ lie over a cusp. Since $\Gamma_P$ is normal in $\Gamma_1$, the conjugated group in (b) is again a subgroup of $\Gamma_P$, so we may assume that the cusp is $[e]$. Let $N(0,i\sigma)$ with $\sigma>0$ generate $Z_c$, and put $u=\exp(2\pi x_e/\sigma)$. Choose $z_0\in\C$ over $y$. If the stabilizer of $z_0$ is generated by a complex reflection, the mirror of that reflection passes through $[e]$, so it is the vertical line $\{x_g=z_0\}$ by Lemma~3.5. The real Heisenberg translation $N(-z_0,s)$ with $2\,\mathrm{Re}\,s=-|z_0|^2$ fixes $e$, commutes with $Z_c$, preserves $\rho$ and has Jacobian determinant $1$. It moves $z_0$ to $0$ and multiplies $u$ by a nonvanishing holomorphic function. In the new coordinates the reflection is $S_{g,\zeta}$ for some $\zeta\in\mu_4$, and it acts by $(x_e,x_g)\mapsto(x_e,\zeta x_g)$. Let $m$ be the order of $\zeta$, with $m=1$ if the stabilizer is trivial. Then $(u,v)$ with $v=x_g^m$ are coordinates on $Y$ near $y$, $B=\{u=0\}$, and $\Delta_Y=(1-\frac1m)\{v=0\}$ near $y$. In particular $Y$ is smooth.

\emph{The function $\Phi$.} Choose a smooth volume form $\Omega_0$ on $Y$, smooth Hermitian metrics on $\mathcal O(B)$ and on $\mathcal O(D)$ for each $D$, and canonical sections $s_B,s_D$. Put
\[
\omega_0=2\pi\Bigl(c_1(K_Y,\Omega_0)+\sum_D(1-\tfrac1{m_D})c_1(D)+c_1(B)\Bigr),
\]
\[
\Phi=\log\frac{\omega^2}{\Omega_0}+\sum_D(1-\tfrac1{m_D})\log\|s_D\|^2+\log\|s_B\|^2 .
\]
The form $\omega_0$ is smooth on $Y$ and represents $2\pi(K_Y+\Delta_Y+B)$. Away from $B$ and the support of $\Delta_Y$, $\mathrm{Ric}(\omega)=-\omega$ and the Poincar\'e--Lelong formula give $i\partial\bar\partial\Phi=\omega-\omega_0$. Near the image of $x\in\B^2$ we have $\omega^2=F\,|ds_1\wedge ds_2|^2$ with $F$ smooth and positive, and $|dv_j|=m_j|s_j|^{m_j-1}|ds_j|$. The powers of $|s_j|$ cancel against the terms with $s_D$, so $\Phi$ is a smooth function of $(s_1,s_2)$. By continuity, $i\partial\bar\partial\Phi=\omega-\omega_0$ holds on the whole chart. Near $y\in B$ we have $\omega^2=c\,\rho^{-3}|dx_e\wedge dx_g|^2$, $|dx_e|=\frac{\sigma}{2\pi}|u|^{-1}|du|$ and $|dx_g|=\frac1m|v|^{\frac1m-1}|dv|$. Hence $\Phi=-3\log\rho+\Psi$ with $\Psi$ smooth in $(u,v)$, and $\rho=-\frac{\sigma}{\pi}\log|u|-|v|^{2/m}$.

\emph{Integration.} Let $\Sigma\subset\hat C$ be the preimage of $B$, of the singular points of the support of $\Delta_Y$, and, if $C$ is not a component of $\Delta_Y$, of the whole support of $\Delta_Y$. It is finite, and on $\hat C\setminus\Sigma$ the function $\Phi\circ\nu$ is smooth with $i\partial\bar\partial(\Phi\circ\nu)=\nu^*(\omega-\omega_0)$. Let $q\in\Sigma$, let $t$ be a local parameter at $q$ with $r=|t|$, and put $t=\tau^4$. If $\nu(q)\notin B$, write $v_j(t)$ for the coordinates of $\nu(t)$. The functions $v_j(\tau^4)$ have holomorphic $m_j$-th roots, because $m_j$ divides $4$. So the curve lifts to the chart, $\Phi\circ\nu$ is a smooth function of $\tau$, and $r\partial_r(\Phi\circ\nu)=O(r^{1/4})$. If $\nu(q)\in B$, write $u(t)=\alpha t^a+\dots$ with $a\ge1$. In the same way $\Psi\circ\nu$ and $|v(t)|^{2/m}$ are smooth functions of $\tau$. Hence $r\partial_r\rho=-\frac{\sigma a}{\pi}+O(r^{1/4})$ and $\rho=\frac{\sigma a}{\pi}|\log r|+O(1)$, so $r\partial_r(\Phi\circ\nu)=O(1/|\log r|)$. Let $\hat C_\varepsilon$ be $\hat C$ minus the discs $|t|<\varepsilon$ around the points of $\Sigma$. By Stokes' theorem,
\[
\int_{\hat C_\varepsilon}\nu^*(\omega-\omega_0)=-\frac12\sum_{q\in\Sigma}\int_0^{2\pi}\bigl(r\partial_r(\Phi\circ\nu)\bigr)\big|_{r=\varepsilon}\,d\theta ,
\]
which tends to $0$. Since $\nu^*\omega\ge0$ and $\nu^*\omega_0$ is smooth on $\hat C$, we get $\int_{\hat C}\nu^*\omega=\int_{\hat C}\nu^*\omega_0=2\pi(K_Y+\Delta_Y+B)\cdot C$. $\square$

\subsection*{The plane quotient}

\textbf{Proposition 3.8 (Quotient of $\Gamma_P$).} The Baily--Borel compactification $\bar X$ of $X=\B^2/\Gamma_P$ is isomorphic to $\PP^2$. Under this isomorphism the images of the mirrors of type B are the lines $\ell_1,\dots,\ell_4$, and the images of the mirrors of type A are the diagonals $m_1,m_2,m_3$. The cusps are the six triple points, and the points $[n]$ with $H(n,n)=-1$ map to the three double points. In particular $\B^2/\Gamma_P\cong(\PP^2\setminus T,\Delta)$ as orbifolds.

\emph{Proof.} \emph{Step 1: counting.} Let $Y$ be the toroidal compactification, $B=\sum_cB_c$ its boundary, and $\pi:Y\to\bar X$ the contraction of the six curves $B_c$. By Lemma~3.4 and Lemma~3.5, $Y$ is smooth and each $B_c$ is a smooth rational curve of self-intersection $-1$. So $\bar X$ is a smooth projective surface. Let $n_B$ and $n_A$ be the numbers of image curves of mirrors of type B and type A, and $n_p$ the number of images of points $[n]$ with $H(n,n)=-1$. By Lemma~3.6, an image curve of type B has three branches at cusps and one of type A has two. By Lemma~3.5 each cusp carries two branches of type B and one of type A. Hence $3n_B=12$ and $2n_A=6$, that is, $n_B=4$ and $n_A=3$. We count pairs of a branch of type A and an image of a point $[n]$ on it. By Lemma~3.6, the normalization of each curve of type A contains exactly two such points. By Lemma~3.4(3), each image of a point $[n]$ lies on exactly two branches of type A, because its stabilizer preserves each of the two mirrors through it. Hence $2n_A=2n_p$, and $n_p=3$.

\emph{Step 2: the Euler number.} The orbifold Euler number of $\B^2/\Gamma_1$ is $1/32$, so $e_{\rm orb}(X)=24/32=3/4$. Indeed, Holzapfel's formula gives $|d_K|^{5/2}L(3,\chi_K)/(32\pi^3)$ for $\SU(H;\mathcal O_K)$ [8, Theorem~5A.4.7], and $L(3,\chi_{-4})=\pi^3/32$. The group $\SU(H;\Z[i])$ maps isomorphically onto $\Gamma_1$, because cubing is a bijection on $\mu_4$. Stover states the value $1/32$ for the same group, written with an equivalent Hermitian form [15, Section~5]. Mirrors of type B meet nothing (Lemma~3.4(2)). So each curve of type B, minus its three cusps, is an embedded copy of $\PP^1$ minus three points, with local group of order $4$. Each curve of type A, minus its two cusps and two special points, has Euler number $-2$ and local group of order $2$. The three points have local group of order $4$. Let $X^\circ$ be the complement of the branch locus in $X$. Then
\[
\tfrac34=e(X^\circ)+4\cdot\tfrac{-1}4+3\cdot\tfrac{-2}2+3\cdot\tfrac14 ,
\]
so $e(X^\circ)=4$ and $e(\bar X)=4-4-6+3+6=3$.

\emph{Step 3: a curve of type B.} Let $\ell$ be the image of a mirror of type B and $\tilde\ell\subset Y$ its closure. By Lemmas~3.4--3.6, $\tilde\ell$ is a smooth rational curve that meets $B$ transversally in three points and meets no other component of the branch divisor $\Delta_Y=\frac34\sum(\text{type B})+\frac12\sum(\text{type A})$. On the mirror, $\omega$ is $\frac32$ times a hyperbolic metric of curvature $-1$, and $e(\ell^\circ)=-1$, so $\frac1{2\pi}\int_\ell\omega=\frac32$. By Lemma~3.4 and the proof of Lemma~3.5, $\Gamma_P$ satisfies the assumptions of Lemma~3.7, and the lemma gives
\[
\tfrac1{2\pi}\int_{\tilde\ell}\omega=(K_Y+\Delta_Y+B)\cdot\tilde\ell .
\]
Adjunction gives $K_Y\cdot\tilde\ell=-2-\tilde\ell^2$. Hence $\frac32=-2-\tilde\ell^2+\frac34\tilde\ell^2+3$, so $\tilde\ell^2=-2$. Let $m_c=\tilde\ell\cdot B_c$. Then $\sum_cm_c=3$, and
\[
\ell^2=\tilde\ell^2+\sum_cm_c^2\ge1,\qquad K_{\bar X}\cdot\ell=(K_Y-B)\cdot\tilde\ell=-3 .
\]

\emph{Step 4: $\bar X\cong\PP^2$.} The curve $\ell$ is nef with $K_{\bar X}\cdot\ell<0$, so $K_{\bar X}$ is not pseudo-effective and $\bar X$ is ruled. If $q(\bar X)>0$, the rational curve $\ell$ would lie in a fiber of the map to the Albanese curve, contradicting $\ell^2>0$. So $\bar X$ is rational. Since $e(\bar X)=3$, we get $b_2(\bar X)=1$ and $\bar X\cong\PP^2$. If $\ell$ has degree $d$, then $-3d=K_{\bar X}\cdot\ell=-3$, so $\ell$ is a line. Thus the four curves of type B are lines. Each cusp lies on exactly two of them, so the six cusps are their six intersection points and no three of the lines are concurrent.

\emph{Step 5: the curves of type A.} A curve $m$ of type A passes through two cusps, and they are distinct because each cusp carries one branch of type A. By Lemma~3.4(2), $m$ meets each line $\ell_i$ only at cusps. It does so transversally, because the strict transforms meet $B_c$ at distinct points (Lemma~3.5). Hence $\deg m=m\cdot\ell_i$ is the number of cusps of $m$ on $\ell_i$, for each $i$. Each cusp lies on two lines, so summing over $i$ gives $4\deg m=4$. Thus $m$ is a line through two vertices that lie on no common $\ell_i$, that is, a diagonal. The three curves of type A are the three diagonals, and the points $[n]$ are their intersection points. The weights are given by Lemma~3.4. $\square$

\subsection*{Uniformization of the cuboid surface}

\textbf{Proof of Theorem 1.} By Proposition~3.8 the orbifold fundamental group of $(\PP^2\setminus T,\Delta)$ is $\Gamma_P$, where $T$ is the set of triple points. By Lemma~2.2, the orbifold $(\bar S\setminus\{\text{nodes}\},\frac12\bar L)$ is a Galois cover of it with group $W\cong(\Z/2)^6$. Hence it equals $\B^2/\Lambda'$ for a normal subgroup $\Lambda'\subset\Gamma_P$ with $\Gamma_P/\Lambda'\cong(\Z/2)^6$.

The first homology of the complement of seven lines in $\PP^2$ is $\Z^7$ modulo the sum of the meridians. Removing the triple points does not change it. The orbifold relations $\gamma^4=1$ and $\gamma^2=1$ on the meridians vanish modulo $2$. Hence $H_1(\Gamma_P;\mathbb F_2)\cong\mathbb F_2^6$. Since $(\Z/2)^6$ is elementary abelian, $\Lambda'$ contains $\Gamma_P^{2}=\langle\gamma^2:\gamma\in\Gamma_P\rangle$, which also contains all commutators. Both subgroups have index $64$, so $\Lambda'=\Gamma_P^2$.

Reduction modulo $4$ maps $\Gamma_P^2$ onto $\langle x^2:x\in K_4\rangle=F$, so $\Gamma_P^2\subset\pi_4^{-1}(F)=\Lambda$. Here we use $\Gamma(4)\subset\Gamma_P$. Both subgroups have index $512/8=64$ in $\Gamma_P$, so $\Lambda'=\Lambda$.

A normal compactification by finitely many points is unique, so $\bar S$ is the Baily--Borel compactification of $\B^2/\Lambda$. The minimal resolution $S$ is the toroidal compactification. To see this, use the cusp $[e]$ and the coordinates of Lemma~3.5. There $\Lambda$ has horizontal lattice $J=2(1+i)\Z[i]$, central generator $N(0,4i)$ and a rotation part of order $2$ (Appendix~A.3). The rotation part is generated by $R_{w_0}$, which acts by $x_g\mapsto-x_g$. The maps $z\mapsto-z+\xi$ with $\xi\in J$ have their fixed points in $(1+i)\Z[i]$, which gives four classes modulo $J$. Each class contains the foot $-\bar a$ of the mirror of $w_a$ for some $a\in(1+i)\Z[i]$, and $w_a$ is of type B. So $R_{w_a}=S_{w_a}^2$ lies in $\Gamma_P^2=\Lambda$. It fixes that mirror pointwise, and its linear part at the foot is $\mathrm{diag}(-1,1)$ in the coordinates $(x_g+\bar a,q)$. Since the rotation part has order $2$, the stabilizer of the foot modulo the center is generated by $R_{w_a}$, and every point of $\C$ outside these four classes has trivial stabilizer. As in Lemma~3.5, the toroidal compactification is therefore smooth along its boundary curve $(\C/J)/\{\pm1\}\cong\PP^1$, which has self-intersection $-2$ (Appendix~A.3). Contracting this curve gives the node of $\bar S$, so the toroidal compactification is the minimal resolution. The four fixed points are the points where $E_p$ meets $L$. The curve $\C/J$ has multiplication by $\Z[i]$, which explains the cross-ratio $-1$ in Lemma~2.1.

Finally, $\Lambda$ is normal in $\Gamma_1$ because $F$ is normal in $G_4$. Deck transformations extend over the cusps, so $\Gamma_1/\Lambda$ acts faithfully on $\bar S$. Stoll and Testa proved that $|\mathrm{Aut}(\bar S)|=1536$ [14, Theorem~1.1], so the deck group is the full automorphism group. $\square$

\textbf{Remark 3.9.} Theorem~1 can also be predicted numerically. By Lemma~2.1, the pair $(S,D)$ satisfies equality $(K_S+D)^2=3e_{\rm orb}$ in the logarithmic Miyaoka--Yau inequality. The characterization of Kobayashi, Nakamura and Sakai [12] then gives a ball-quotient structure without identifying the lattice. The explicit lattice is what makes the curve classification in Section~5 possible, because it determines the mirrors, fixed points and cusps that a complex geodesic can meet.

\textbf{Remark 3.10 (The group $\Gamma_1/\Gamma_P$).} Since $\Gamma_P$ is normal in $\Gamma_1$, the group $\Gamma_1/\Gamma_P=G_2/Z(G_2)$ of order $24$ acts on $\bar X\cong\PP^2$. The action is faithful. Indeed, if $\gamma\in\Gamma_1$ acts trivially on $X$, then $\B^2$ is the union of the closed sets $\{x:\gamma x=gx\}$ with $g\in\Gamma_P$. By Baire's theorem one of them has interior, so $\gamma=g$. By Lemma~3.2(3), $\Gamma_1$ maps mirrors of type B to mirrors of type B, so the action permutes the lines $\ell_1,\dots,\ell_4$. A projective transformation that fixes four lines in general position is the identity. Hence $\Gamma_1/\Gamma_P\cong S_4$. Moreover $G_2\cong\Z/2\times S_4$. Indeed, $G_2$ has $19$ involutions (Appendix~A.1). One of them is the central element $z$, and the other $18$ map to the $9$ involutions of $S_4$, each of which has two lifts. So every lift of an involution of $S_4$ is an involution. Choose lifts $s_1,s_2,s_3$ of $(12),(23),(34)$. Then $(s_1s_3)^2=1$. Replacing $s_2$ and then $s_3$ by their products with $z$ if necessary, we get $(s_1s_2)^3=(s_2s_3)^3=1$. By the Coxeter presentation of $S_4$, the elements $s_j$ generate a complement of $Z(G_2)$. These facts are not used elsewhere.

\section{A Gauss--Bonnet inequality for curves}\label{sec:GB}

Let $\omega$ be the K\"ahler--Einstein form on $\B^2/\Lambda=(S\setminus E,\frac12L)$ induced by $\omega_B$ of Section~\ref{sec:ball}. The metric $h_{\rm amb}=\frac23\omega$ has constant holomorphic sectional curvature $-1$. Its restriction to a complex geodesic is the hyperbolic metric of curvature $-1$.

\textbf{Proposition 4.1.} Let $C\subset S$ be an irreducible curve with $C\not\subset E\cup L$. Let $\nu:\hat C\to C$ be its normalization, $g$ the genus of $\hat C$ and $N=K_S\cdot C$. Then $g\ge1$. If $g=1$, then $\nu(\hat C)\setminus(E\cup L)$ is totally geodesic, every branch of $C$ at a point of $E\cup L$ is smooth and meets $E$ or $L$ transversally, $C$ avoids the $192$ points of $E\cap L$, and $\nu$ is an immersion away from $\nu^{-1}(E\cup L)$.

\emph{Proof.} \emph{Step 1: the area is $4\pi N$.} By Theorem~1, the stabilizers in $\Lambda$ of points of $\B^2$ are generated by complex reflections, and the pointwise stabilizer of a mirror in $\Lambda$ is nontrivial exactly when the image of the mirror lies in $L$, and then it has order $2$. By the proof of Theorem~1, $S$ is the toroidal compactification of $\B^2/\Lambda$ with boundary $E$, and assumption (b) of Lemma~3.7 holds. So Lemma~3.7 applies with $Y=S$, $B=E$ and $\Delta_Y=\frac12L$. With Lemma~2.1(3) it gives
\[
\frac1{2\pi}\int_{\hat C}\nu^*\omega=(K_S+E+\tfrac12L)\cdot C=3N .
\]
Let $\Sigma=\nu^{-1}(E\cup L)$, a finite set. The metric $h=\frac23\nu^*\omega$ on $\hat C\setminus\Sigma$ has area $4\pi N$.

We fix local notation for Steps 2 and 3. Near a point of $L\setminus E$ there are local coordinates $(u,v)$ on $S$ with $L=\{v=0\}$, and an orbifold chart $(u,s)$ with $v=s^2$, in which $\omega$ is a smooth K\"ahler form. Near a cusp, use Siegel coordinates $(z,w)$ in which $\B^2=\{\rho>0\}$ with $\rho=\mathrm{Im}\,w-|z|^2$. Then $\omega=-3i\partial\bar\partial\log\rho$, and $u=e^{2\pi i w/\ell}$ is a coordinate transverse to $E$ for a suitable $\ell>0$, so $\rho=-\frac{\ell}{2\pi}\log|u|-|z|^2$. Near a point of $E\cap L$, a Heisenberg translation moves the fixed point of the reflection to $z=0$. The reflection then acts by $z\mapsto-z$, and $v=z^2$. Let $t$ be a local parameter on $\hat C$ at $q\in\Sigma$. If $\nu(q)\in E$ write $u(t)=\alpha t^{a_q}+\dots$, and if $\nu(q)\in L$ write $v(t)=\beta t^{b_q}+\dots$. Here $a_q,b_q\ge1$ are the local intersection multiplicities with $E$ and $L$, and we set them to $0$ when $\nu(q)$ is not on the divisor.

\emph{Step 2: Gauss--Bonnet.} Write $h=H(t)\,|dt|^2$ locally, and identify $h$ with its area form $\frac i2H\,dt\wedge d\bar t$. By the Gauss equation, the curvature of $h$ satisfies $K(h)=-1-|\mathrm{II}|^2\le-1$, with equality exactly where the second fundamental form vanishes. Equivalently, $i\partial\bar\partial\log H=-K(h)\,h\ge h$. For $q\in\Sigma'=\Sigma\cup\{d\nu=0\}$ define
\[
\rho_q=-\lim_{\varepsilon\to0}\frac1{4\pi}\int_0^{2\pi}\varepsilon\,\partial_r\log H\,d\theta .
\]
Integrating over $\hat C$ minus small discs and using monotone convergence gives
\begin{equation}\label{eq:GB}
2N=\frac1{2\pi}\int h\;\le\;\frac1{2\pi}\int i\partial\bar\partial\log H \;=\;2g-2+\sum_{q\in\Sigma'}\rho_q ,
\end{equation}
with equality only if $\nu(\hat C)$ is totally geodesic away from $\Sigma$.

\emph{Step 3: local terms.} We compute $\rho_q$ in four cases.
\begin{enumerate}
\item If $\nu(q)\notin E\cup L$ and $d\nu$ vanishes to order $k\ge0$ at $q$, then $H\sim c|t|^{2k}$ and $\rho_q=-k\le0$.
\item If $\nu(q)\in L\setminus E$, write $u(t)-u(0)$ with leading order $t^m$, $m\ge1$, and $m=\infty$ if $u$ is constant. In the orbifold chart $s(t)\sim t^{b_q/2}$, and $h$ is comparable to $|u'|^2+|s'|^2$. Hence $H=|t|^{2\kappa}(c+O(|t|^{1/2}))$ with $\kappa=\min(m-1,\frac{b_q}2-1)$ and $c>0$. This expansion may be differentiated. Indeed, put $t=\tau^2$. Then $u$ and $s$ are holomorphic in $\tau$, so in the variable $\tau$ the metric is $|\tau|^{2k}\psi(\tau)\,|d\tau|^2$ with $k\ge0$ and $\psi$ smooth and positive. Hence $r\partial_r\log H=2\kappa+O(r^{1/2})$. This gives $\rho_q=\max(1-m,1-\frac{b_q}2)\le\frac{b_q}2$, with equality only if $b_q=1$.
\item If $\nu(q)\in E\setminus L$, the formula $h=-2i\partial\bar\partial\log\rho$ in Siegel coordinates gives
\[
H=\frac4{\rho^2}\,|\partial_t\rho|^2+\frac4\rho\,|z'|^2,\qquad \rho=-\tfrac{\ell}{2\pi}\log|u(t)|-|z(t)|^2 .
\]
Here $z$ is smooth, $\partial_t\rho=-\frac{\ell a_q}{4\pi t}+O(1)$ and $\rho=-\frac{\ell a_q}{2\pi}\log|t|+O(1)$. Hence
\[
H=\frac{1}{|t|^2\log^2|t|}\Bigl(1+O\bigl(|\log|t||^{-1}\bigr)\Bigr),\qquad r\partial_r\log H=-2+O\bigl(|\log r|^{-1}\bigr).
\]
The leading term does not depend on $a_q$. Hence $\rho_q=1\le a_q$, with equality only if $a_q=1$.
\item If $\nu(q)\in E\cap L$, the same formula holds in the orbifold chart $(u,z)$ with $v=z^2$, and $|z(t)|^2=|v(t)|$. The term $\frac4\rho|z'|^2=O(|t|^{b_q-2}/|\log|t||)$ is dominated by $\frac4{\rho^2}|\partial_t\rho|^2\sim(|t|^2\log^2|t|)^{-1}$. To differentiate, put $t=\tau^2$ as in (2). Then $z$ is holomorphic in $\tau$, and the computation of (3) in the variable $\tau$, with $a_q$ replaced by $2a_q$, gives $r\partial_r\log H=-2+O(|\log r|^{-1})$. Hence $\rho_q=1<a_q+\frac{b_q}2$.
\end{enumerate}
In every case $\rho_q\le a_q+\frac12b_q$, and $\sum_q(a_q+\frac12b_q)=D\cdot C=2K_S\cdot C=2N$ by Lemma~2.1(3). Inserting this into \eqref{eq:GB} gives $2N\le2g-2+2N$, that is, $g\ge1$. If $g=1$, every inequality is an equality. Then $\mathrm{II}\equiv0$, all $a_q,b_q\le1$, no $q$ lies over $E\cap L$, and $k=0$ at every interior point. A branch with $a_q=1$ or $b_q=1$ is smooth and transverse to $E$ or $L$. $\square$

\section{Totally geodesic curves of genus one}\label{sec:tg}

In this section $C$ is a curve of genus one. By Proposition~4.1 it is totally geodesic, so it comes from a complex geodesic $\B^1_v$ with $v\in\Z[i]^3$. When $H(v,v)\ge2$ we compare two descriptions of its image $C'$ in the plane. The degree of $C'$ is minus the orbifold Euler number of $\B^1_v/G_v$, which is computed from the genus, the cusps and the cone points of this curve. These points, together with the points where $\B^1_v$ crosses a mirror of type A non-orthogonally, determine the local intersections of $C'$ with the seven lines of $\Delta$ (Lemma~5.2 and Table~\ref{tab:branches}). Comparing the two expressions leaves only the six lines of Figure~\ref{fig:six}.

Let $C$ be as in Proposition~4.1 with $g=1$, and let $\mathrm{pr}:\B^2\to\B^2/\Lambda=S\setminus E$ be the quotient map. The preimage of $C\setminus E$ under $\mathrm{pr}$ is a closed analytic curve in $\B^2$, and its irreducible components form a locally finite family. Let $Z$ be one of them. By Theorem~1, $\mathrm{pr}$ is unramified over $S\setminus(E\cup L)$ and is a local isometry there. So $Z$ is totally geodesic on a nonempty open subset by Proposition~4.1. There $Z$ is an open piece of $\B^2\cap\PP(v^\perp)$ for some $v$ with $H(v,v)>0$. Since $Z$ is irreducible, it lies in $\PP(v^\perp)$, and since it is closed in $\B^2$, it is the complex geodesic $\B^1_v=\B^2\cap\PP(v^\perp)$.

Let $\Lambda_v$ be the stabilizer of $\B^1_v$ in $\Lambda$. It acts properly discontinuously on $\B^1_v$. Two distinct complex geodesics meet in at most one point, so by local finiteness a general point of $\B^1_v$ lies on no other component. If $x,y\in\B^1_v$ are general and $\mathrm{pr}(x)=\mathrm{pr}(y)$, then $y=\gamma x$ with $\gamma\in\Lambda$, and $\gamma\B^1_v$ is a component through $y$, so $\gamma\in\Lambda_v$. So the map $\B^1_v/\Lambda_v\to C\setminus E$ is generically injective. It is also proper. Indeed, a compact subset of $S\setminus E$ is the image of a compact set $K\subset\B^2$, only finitely many components meet $K$, and so the part of $\B^1_v$ over $\mathrm{pr}(K)$ is covered by finitely many $\Lambda_v$-translates of compact sets. Hence the map is finite and birational. Since $\B^1_v/\Lambda_v$ is smooth, it is the normalization $\hat C\setminus\nu^{-1}(E)$. The hyperbolic metric of $\B^1_v$ descends to the metric $h$ of Proposition~4.1, whose area is $4\pi N$. So the image of $\Lambda_v$ in $\PU(v^\perp)$ is a lattice of coarea $4\pi N$.

The line $\C v$ is defined over $\Q(i)$. Indeed, lift the elements of $\Lambda_v$ to $\U(H;\Z[i])$. A lift preserves $\C v$ and acts on it by a scalar, so the commutator of two lifts fixes $v$. These commutators do not depend on the choice of lifts. On $v^\perp$ they act through the commutator subgroup $\Lambda_v'$ of the lattice. A lattice in $\PU(1,1)$ is not abelian, so $\Lambda_v'$ is nontrivial, and its common fixed set in $\B^1_v\cup\partial\B^1_v$ has at most two points. This set is invariant under the lattice, so it is empty, because a lattice has no finite orbit there. A nonzero vector of $v^\perp$ fixed by all commutators would give a common fixed point: the vector itself if it is not positive, and its orthogonal complement in $v^\perp$ otherwise. Hence $\C v$ is the common fixed space of the commutators. They are matrices over $\Z[i]$, so $\C v$ is defined over $\Q(i)$. We take $v\in\Z[i]^3$ primitive and write $d=H(v,v)\in\Z_{>0}$. If $d=1$, then $\B^1_v$ is a mirror. In this section we assume $d\ge2$ and study the plane curve $C'=\phi(C)$. Let $G_v$ be the stabilizer of $\B^1_v$ in $\Gamma_P$.

\textbf{Linear charts.} Let $x=[n']\in\B^2$. The map $y\mapsto[n'+y]$ from a neighbourhood of $0$ in $x^\perp$ to $\B^2$ is a chart. The stabilizer of $x$ in $\U(H)$ acts on it linearly, and a complex geodesic $\B^1_u$ through $x$ appears as the line $u^\perp\cap x^\perp$. In particular two distinct complex geodesics through $x$ meet transversally there. Suppose a mirror $\B^1_w$ passes through $x\in\B^1_v$. In the basis of $x^\perp$ formed by $w$ and a generator of $w^\perp\cap x^\perp$, the reflection $S_{w,\zeta}$ acts as $\mathrm{diag}(\zeta,1)$, and the mirror is the second axis. We say that $\B^1_v$ crosses $\B^1_w$ \emph{orthogonally} if $H(v,w)=0$. This holds exactly when the line of $\B^1_v$ is the first axis $\C w$.

\textbf{Lemma 5.1 (Local structure).} Assume $d\ge2$.
\begin{enumerate}
\item The group $G_v$ acts faithfully on $\B^1_v$.
\item Every mirror of type B that meets $\B^1_v$ crosses it orthogonally.
\item Let $y\in\B^1_v$. If $y$ lies on a mirror of type B, the stabilizer of $y$ in $G_v$ is cyclic of order $4$. If $y=[n]$ with $H(n,n)=-1$, or if $y$ lies on exactly one mirror of type A and $\B^1_v$ crosses it orthogonally, the stabilizer has order $2$. Otherwise it is trivial.
\end{enumerate}

\emph{Proof.} (1) A nontrivial element of $\Gamma_P$ that fixes $\B^1_v$ pointwise has finite order. By Lemma~3.3 its fixed set in $\B^2$ is either a point $[n]$ with $H(n,n)=-1$ or a mirror $\B^1_w$ with $H(w,w)=1$. Since $d\ge2$, neither contains $\B^1_v$.

(2) Let $w$ be of type B with $\B^1_w\cap\B^1_v=\{x\}$. By Lemmas~3.3 and~3.4 the stabilizer of $x$ in $\Gamma_P$ is $\langle S_w\rangle$. The image of $x$ in $S$ lies on $L$, where the orbifold weight is $2$ by Theorem~1. Hence the stabilizer of $x$ in $\Lambda$ is $\langle R_w\rangle$. In the coordinates $(a,b)$ of the linear chart, $R_w(a,b)=(-a,b)$, so $(b,a^2)$ are local coordinates on $S$ near the image of $x$, and $L=\{a^2=0\}$. If the crossing is not orthogonal, $\B^1_v$ is a line $b=\kappa a$ with $\kappa\ne0$. Its image is the smooth branch $a\mapsto(\kappa a,a^2)$ of $C$, which meets $L$ with multiplicity $2$. This contradicts the transversality in Proposition~4.1.

(3) By Lemmas~3.3 and~3.4, the stabilizer of $y$ in $\Gamma_P$ is $\langle S_w\rangle$ if $y$ lies on a mirror $\B^1_w$ of type B, and $\langle R_w\rangle$ if $y$ lies on exactly one mirror $\B^1_w$ of type A. It is $\{1,R_{u_1},R_{u_2},R_n\}$ if $y=[n]$, and it is trivial otherwise. An element of this group lies in $G_v$ exactly when it preserves the line of $\B^1_v$ in the linear chart at $y$. The matrices $\mathrm{diag}(i,1)$ and $\mathrm{diag}(-1,1)$ preserve only the two axes. The second axis is the mirror, and $\B^1_v$ is not a mirror. By (2), the line of $\B^1_v$ is the first axis in the first case. There $S_w$ acts on it by $i$, so the stabilizer is cyclic of order $4$. In the second case the stabilizer is $\langle R_w\rangle$ or trivial, according to whether the crossing is orthogonal. At $[n]$ we use the basis $u_1,u_2$ of $n^\perp$. Then $R_{u_1}=\mathrm{diag}(-1,1)$, $R_{u_2}=\mathrm{diag}(1,-1)$ and $R_n$ acts as $-1$. The two axes are the mirrors of $u_2$ and $u_1$, so the line of $\B^1_v$ is not an axis, and the stabilizer is $\langle R_n\rangle$. $\square$

Let $\hat C'$ be the smooth compactification of $\B^1_v/G_v$. Let $g'$ be its genus and $c'$ its number of cusps. Let $n_4$ be the number of its cone points of order $4$. Let $n_2$ be the number of cone points of order $2$ that lie on exactly one mirror of type A, and $n_{22}$ the number of cone points at points $[n]$. Finally let $t_2$ be the number of points of $\hat C'$ where $\B^1_v$ crosses a mirror of type A non-orthogonally, away from the points $[n]$. Since $\Lambda$ is normal in $\Gamma_P$, the group $\Lambda_v$ is normal in $G_v$. The finite group $G_v/\Lambda_v$ acts on $\B^1_v/\Lambda_v$ and hence on its smooth compactification $\hat C$, and $\hat C'=\hat C/(G_v/\Lambda_v)$. The map $\hat C\to\PP^2$ induced by $\phi$ is invariant under this group, because on $\B^1_v$ it is the quotient map to $\B^2/\Gamma_P=\PP^2\setminus T$ of Proposition~3.8. So it descends to a map $\nu':\hat C'\to\PP^2$ with image $C'$. Let $\delta$ be the degree of $C'$. Since $\B^1_v$ is not a mirror, $C'$ is none of the seven lines of $\Delta$.

\textbf{Lemma 5.2 (Branches of the plane curve).} Assume $d\ge2$. Then $\nu'$ is birational onto $C'$. Each point $\hat q\in\hat C'$ gives one branch of $C'$ at $p=\nu'(\hat q)$. The local intersection multiplicities of this branch with the lines of $\Delta$ are as follows.
\begin{enumerate}
\item If $\hat q$ is a cusp, then $p$ is a triple point. The branch is smooth and meets each of the three lines of $\Delta$ through $p$ with multiplicity $1$.
\item If $p$ lies on some $\ell_i$ and is not a triple point, then $\hat q$ is a cone point of order $4$, and the multiplicity with $\ell_i$ is $1$.
\item If $p$ lies on some $m_j$ and is neither a triple point nor a double point, the multiplicity with $m_j$ is $1$ if $\hat q$ is a cone point and $2$ otherwise.
\item If $p$ is a double point $m_j\cap m_k$, then $\hat q$ is a cone point of order $2$, and the multiplicities with $m_j$ and $m_k$ are $1$.
\end{enumerate}

\emph{Proof.} Two distinct complex geodesics meet in at most one point. The translates of $\B^1_v$ under $\Gamma_P$ are irreducible components of the preimage of $C'\setminus T$ in $\B^2$, which is a closed analytic curve. So they form a locally finite family, and a general point of $\B^1_v$ lies on no other translate, and $\nu'$ is birational onto its image.

Let $p\notin T$ be the image of $x\in\B^2$. Near $p$, the plane $\PP^2$ is the quotient of the linear chart at $x$ by the stabilizer of $x$ in $\Gamma_P$. The points of $\hat C'$ over $p$ correspond to the translates $\gamma\B^1_v$ through $x$, taken up to this stabilizer. The corresponding branch is the image of the line of $\gamma\B^1_v$. On a mirror of type B, the quotient map is $(a,b)\mapsto(a^4,b)$ and $\ell_i=\{a^4=0\}$. By Lemma~5.1, the line is the axis $b=0$, so the branch is a smooth curve meeting $\ell_i$ with multiplicity $1$, and $\hat q$ is a cone point of order $4$. On a single mirror of type A, the quotient map is $(a,b)\mapsto(a^2,b)$ and $m_j=\{a^2=0\}$. An orthogonal crossing gives the axis $b=0$, with multiplicity $1$. A line $b=\kappa a$ with $\kappa\ne0$ gives the branch $a\mapsto(a^2,\kappa a)$, with multiplicity $2$. At $[n]$ the quotient map is $(a_1,a_2)\mapsto(a_1^2,a_2^2)$. A line $a_2=\kappa a_1$ with $\kappa\ne0$ maps to the line $A_2=\kappa^2A_1$, which meets both axes with multiplicity $1$. This proves (2)--(4).

For (1), let $[e']\in\partial\B^1_v$ be a cusp of $G_v$, fixed by a parabolic element $\gamma\in G_v$. Lift $\gamma$ to $\U(H;\Z[i])$, and let $A$ be its restriction to $v^\perp$, which is defined over $\Q(i)$. Since $\gamma$ is parabolic on $\B^1_v$, the map $A$ has a single eigenvalue $\lambda$, with a one-dimensional eigenspace. Then $\lambda=\frac12\operatorname{tr}A\in\Q(i)$, so the eigenline $\C e'=\ker(A-\lambda)$ is defined over $\Q(i)$. We take $e'\in\Z[i]^3$ primitive. It is isotropic, so by Lemma~3.2(1) the point $[e']$ is a cusp of $\Gamma_1$ and hence of $\Gamma_P$. So $p$ is a triple point by Proposition~3.8. Since $\Gamma_P$ is normal in $\Gamma_1$, every element of $\Gamma_1$ induces an automorphism of $\bar X$ that maps mirror images to mirror images. By Lemma~3.2(1) we may therefore assume $[e']=[e]$, in the notation of Lemma~3.5. Then $v=\alpha e+\beta g$ with $\alpha,\beta\in\Z[i]$, and $d=|\beta|^2\ge2$. Since $H(x,v)=x_g\bar\beta+\bar\alpha$, the geodesic $\B^1_v$ is the vertical line $x_g=z_0$ with $z_0=-\bar\alpha/\bar\beta$. If $z_0\in\Z[i]$, then $v=\beta w_{-\bar z_0}$, which contradicts the primitivity of $v$. So $z_0\notin\Z[i]$.

By the proof of Lemma~3.5, the group $P\cap\Gamma_P$ acts on $x_g$ through the maps $z\mapsto i^kz+\xi$ with $\xi\in2\Z[i]$. Such a map with $k\ne0$ fixes $\xi/(1-i^k)\in\Z[i]$. The elements that act trivially on $x_g$ form $Z(N_P)$. Hence the point $(z_0,0)$ has trivial stabilizer in $(P\cap\Gamma_P)/Z(N_P)$, and $(x_g,q)$ are local coordinates on $Y$ near it. The closure of the branch is the curve $x_g=z_0$. It is smooth and meets $B_c$ transversally. The mirrors through $c$ meet $B_c$ over their feet, which lie in $\Z[i]$. So the branch meets $B_c$ at a point where no strict transform of a line of $\Delta$ meets it. By Proposition~3.8, $\pi:Y\to\PP^2$ is the blow-up of the triple points. Hence the branch of $C'$ at $p$ is smooth, and its tangent direction differs from those of the three lines of $\Delta$ through $p$. $\square$

Table~\ref{tab:branches} collects Lemma~5.1(3) and Lemma~5.2. Every point of $\hat C'$ over a line of $\Delta$ appears in it, and every cone point lies over a line of $\Delta$.

\begin{table}[H]
\centering
\begin{tabular}{llcccc}
\hline
point $\hat q$ of $\hat C'$ & image $p$ & number & in \eqref{eq:delta} & with $\sum\ell_i$ & with $\sum m_j$\\
\hline
cusp & triple point & $c'$ & $1$ & $2$ & $1$\\
cone point of order $4$ & on one $\ell_i$ & $n_4$ & $\frac34$ & $1$ & $0$\\
cone point of order $2$ & on one $m_j$ & $n_2$ & $\frac12$ & $0$ & $1$\\
not a cone point & on one $m_j$ & $t_2$ & $0$ & $0$ & $2$\\
cone point of order $2$ & double point & $n_{22}$ & $\frac12$ & $0$ & $2$\\
\hline
\end{tabular}
\caption{The points of $\hat C'$ that map to the lines of $\Delta$. The fourth column is the contribution of the point to $-e_{\rm orb}(\B^1_v/G_v)$ beyond $2g'-2$. The last two columns give the local intersection multiplicity of the branch at $p$ with $\ell_1+\dots+\ell_4$ and with $m_1+m_2+m_3$. Summing each column with the numbers as weights gives \eqref{eq:delta} and \eqref{eq:counts}.}
\label{tab:branches}
\end{table}

\textbf{Proposition 5.3 (The plane curve).} Assume $d\ge2$. Then $C'$ is one of the six lines that join a triple point to the double point off its diagonal:
\[
x=y,\quad x=z,\quad y=z,\quad 2x+y+z=0,\quad x+2y+z=0,\quad x+y+2z=0 .
\]

\emph{Proof.} The proof compares two expressions for $\delta$. Step~1 computes $\delta$ from the hyperbolic area of the geodesic, and Step~2 from the intersections of $C'$ with the lines of $\Delta$.

\emph{Step 1: the degree.} Put $r=[G_v:\Lambda_v]$. The map $\hat C\to\hat C'$ induced by $\B^1_v/\Lambda_v\to\B^1_v/G_v$ has degree $r$, since both groups act faithfully by Lemma~5.1(1). We have $\phi^*\mathcal O_{\PP^2}(1)=\mathcal O_{\bar S}(2)$, and $\mathcal O_{\bar S}(1)$ pulls back to $K_S$ on $S$. Since $N=K_S\cdot C$, the projection formula gives $2N=r\delta$. The area of $\B^1_v/\Lambda_v$ is $4\pi N$, so $e_{\rm orb}(\B^1_v/\Lambda_v)=-2N$, and $e_{\rm orb}(\B^1_v/G_v)=-2N/r=-\delta$. By Lemma~5.1(3),
\begin{equation}\label{eq:delta}
\delta=2g'-2+c'+\tfrac34n_4+\tfrac12(n_2+n_{22}).
\end{equation}

\emph{Step 2: intersections.} Each triple point lies on two of the lines $\ell_i$ and on one diagonal. Summing the local multiplicities of Lemma~5.2 over the four lines $\ell_i$ and over the three diagonals gives
\begin{equation}\label{eq:counts}
4\delta=n_4+2c',\qquad 3\delta=n_2+2t_2+2n_{22}+c'.
\end{equation}

\emph{Step 3: the bound.} Substituting $\frac34n_4=3\delta-\frac32c'$ into \eqref{eq:delta} gives
\[
2\delta=2-2g'+\tfrac12c'-\tfrac12(n_2+n_{22}).
\]
By \eqref{eq:counts}, $c'\le2\delta$. Hence $\delta\le2-2g'-\frac12(n_2+n_{22})$. So $g'=0$ and $\delta\le2$.

\emph{Step 4: no conic.} Suppose $\delta=2$. Then equality holds throughout: $n_2=n_{22}=0$, $c'=4$ and $n_4=0$. The curve $C'$ is a smooth conic, so its four cusp branches lie at four distinct triple points. Since $C'\cdot\ell_i=2$ and $n_4=0$, each line $\ell_i$ contains exactly two of them. The triple points are the intersections $\ell_i\cap\ell_j$. So the four points form a $4$-cycle on $\{1,2,3,4\}$, and the remaining two triple points form a perfect matching. These two lie on a common diagonal $m_k$. The group $S_4$ permutes the lines $\ell_i$ by projective transformations, so we may take $k=3$. The two triple points on $m_3$ are $(0:0:1)$ and $(1:-1:0)$. The conics through the other four triple points form the pencil $\lambda xy+\mu z(x+y+z)$. The conic $C'$ meets $m_3$ only at points that are neither triple points nor double points, and none of them is a cone point. So by Lemma~5.2(3), $C'\cap m_3$ is a single point of multiplicity $2$. But on $m_3=\{y=-x\}$ the pencil restricts to $-\lambda x^2+\mu z^2$, which has a double root only if $\lambda\mu=0$. These members are reducible, a contradiction.

\emph{Step 5: lines.} Now $\delta=1$. Step~3 gives $c'=n_2+n_{22}$, and \eqref{eq:counts} gives $n_4=4-2c'$. Any two triple points lie on a common line of $\Delta$, and $C'$ is not such a line. So $c'\le1$. If $c'=0$, then $n_2=n_{22}=0$, and \eqref{eq:counts} reads $3=2t_2$, which is impossible. Hence $c'=1$ and $n_2+n_{22}=1$. Then \eqref{eq:counts} reads $2=n_2+2t_2+2n_{22}$, so $n_2=0$ and $n_{22}=1$. Thus $C'$ passes through one triple point $p$ and one double point. That double point does not lie on the diagonal through $p$, since otherwise $C'$ would be this diagonal. This gives the six lines in the statement. $\square$

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=0.75,line cap=round]
\begin{scope}\clip (-4.353,-5.276) rectangle (5.324,2.639);
\draw[thick,black!55] (-4.353,2.022) -- (5.324,-0.192);
\draw[thick,black!55] (-4.353,2.555) -- (4.394,-5.276);
\draw[thick,black!55] (-4.353,-2.002) -- (5.324,0.171);
\draw[thick,black!55] (0.972,-5.276) -- (1.014,2.639);
\draw[densely dashed,black!55] (-4.353,2.303) -- (5.324,-3.313);
\draw[densely dashed,black!55] (-3.873,-5.276) -- (5.324,0.493);
\draw[densely dashed,black!55] (-3.144,-5.276) -- (2.263,2.639);
\draw[thick] (-3.674,2.639) -- (-2.477,-5.276);
\draw[thick] (-3.380,-5.276) -- (4.360,2.639);
\draw[thick] (-4.353,-0.715) -- (5.324,0.055);
\draw[thick] (-1.004,2.639) -- (2.236,-5.276);
\draw[thick] (0.061,2.639) -- (4.114,-5.276);
\draw[thick] (-4.353,-0.433) -- (5.324,-1.992);
\fill (-3.553,1.839) circle (3pt);
\fill (4.524,-0.009) circle (3pt);
\fill (1.004,0.796) circle (3pt);
\fill (-0.283,-1.089) circle (3pt);
\fill (0.988,-2.227) circle (3pt);
\fill (0.996,-0.801) circle (3pt);
\filldraw[fill=white,draw=black,thick] (-2.598,-4.476) circle (2.6pt);
\filldraw[fill=white,draw=black,thick] (0.220,-0.351) circle (2.6pt);
\filldraw[fill=white,draw=black,thick] (2.172,-1.484) circle (2.6pt);
\end{scope}
\end{tikzpicture}
\caption{The six lines of Proposition~5.3, drawn in black over the arrangement of Figure~\ref{fig:arrangement}. Each of them joins a triple point to the double point off its diagonal. Their preimages in $\bar S$ are the $48$ curves in Theorem~2(3).}
\label{fig:six}
\end{figure}

\textbf{Remark 5.4.} Proposition~4.1 enters this proof twice: through total geodesy and through Lemma~5.1(2). The second use cannot be dropped. For example, $v=(2,1,1)$ gives a geodesic with $N=16$ and genus $9$ (Appendix~A.5). It crosses the mirror of the type B vector $w=(1,i,1)$ non-orthogonally, because $H(v,w)=1-i\ne0$ and $\langle v,w\rangle$ is positive definite.

\section{Proof of the main results}\label{sec:proof}

\textbf{Proof of Theorem 2.} Let $C\subset\bar S_\C$ be an irreducible curve of geometric genus at most one, and identify it with its strict transform on $S$. If $C\subset E\cup L$, then $C$ is one of the $32$ conics. Otherwise Proposition~4.1 shows that $g=1$ and $C$ is totally geodesic. Let $v$ and $d$ be as in Section~\ref{sec:tg}.

If $d=1$, then $\B^1_v$ is the mirror of $v$. If $v$ is of type B, Proposition~3.8 gives $\phi(C)=\ell_i$ for some $i$, so $C\subset\phi^{-1}(\ell_i)\subset L$, which was excluded. If $v$ is of type A, then $\phi(C)$ is a diagonal $m_k$, and $C$ is a component of $\phi^{-1}(m_k)=\{b_k=0\}$.

If $d\ge2$, Proposition~5.3 shows that $\phi(C)$ is one of six lines. Their preimages are
\[
\phi^{-1}(\{x=y\})=\{a_1^2=a_2^2\},\qquad \phi^{-1}(\{x+y+2z=0\})=\{c^2+a_3^2=0\},
\]
and the images of these under permutations of $a_1,a_2,a_3$. So $C$ is a component of one of the hyperplane sections $a_j=\pm a_l$ with $j\ne l$, or $a_j=\pm ic$.

Each of these $15$ hyperplane sections has degree $16$ and is the union of four curves of degree $4$ and genus one [17, 14]. For example, on $a_1=a_2$ the equations give $b_1^2=b_2^2$ and $b_3^2=2a_1^2$. On $b_3=0$ they give $a_2=\pm ia_1$ and $c^2=a_3^2$. On $a_3=ic$ they give $b_3^2=2c^2$ and $b_1^2+b_2^2=0$. In each case the four choices of signs give four complete intersections of two quadrics in a $\PP^3$. These are the curves in (2) and (3), which proves the theorem. $\square$

\textbf{Proof of Corollary 3.} The surface $S$ is of general type. Let $Z$ be the Zariski closure of $S(K)$. By the Bombieri--Lang conjecture, $Z\ne S$, so $Z$ is a finite union of points and curves. Let $C$ be a curve component of $Z_{\bar K}$. The $K$-points of $C$ that lie on no other component are Zariski dense in $C$, so there are infinitely many of them. A Galois conjugate of $C$ different from $C$ would contain them, but two distinct curves meet in finitely many points. So $C$ is defined over $K$. Infinitely many of these $K$-points are smooth points of $C$, and they lift to its normalization. By Faltings' theorem [5], $C$ has geometric genus at most one, so it is one of the $140$ curves in $\mathcal G$. Each of these curves has no nondegenerate $K$-point. The $48$ exceptional curves map to nodes. The conics lie in $a_1a_2a_3c=0$, and the curves in $b_k=0$ are degenerate by definition. On $a_j=\pm a_l$ with $j,l\le3$ the relation $b_m^2=2a_j^2$ forces $\sqrt2\in K$ unless $a_j=0$. On $a_j=\pm ic$ a nondegenerate point forces $i\in K$. Hence the nondegenerate $K$-points are finite in number. $\square$

\textbf{Proof of Corollary 4.} The forward implication is the argument of Corollary~3, using only the non-density of $S(K)$. Conversely, let $b:S\to\bar S$ be the resolution. Every point of $\bar S^\circ$ is smooth, since the columns of the Jacobian indexed by $b_1,b_2,b_3,c$ have rank four there. Thus $b$ is an isomorphism over this nonempty open set. If $\bar S^\circ(K)$ is finite, $S(K)$ lies in the union of the proper closed set $S\setminus b^{-1}(\bar S^\circ)$ and finitely many closed points.

Over $\Q$, clear denominators, take absolute values and divide all seven entries by their common divisor. Any common divisor of the three edges divides each diagonal, by the four square identities. This gives a unique positive representative with coprime edges. Conversely every such ordered triple determines all four positive diagonals, and changing signs gives $2^7/2=64$ distinct projective points. This proves the last assertion. $\square$

\subsection*{The geometric exceptional set}

Let $b:S\to\bar S$ denote the resolution. For a projective variety of general type, write $\mathcal E(X)$ for the union of its positive-dimensional geometric subvarieties that are not of general type, as in [18] with empty boundary. On a surface these are precisely the curves whose smooth projective models have genus zero or one. In particular, Theorem~2 gives the $140$ curves of $\mathcal G$ on $S$ and the $92$ curves of the theorem on $\bar S$. For the application over $\Q$ one can work over $\overline{\Q}\subset\C$. Each of the listed curves is defined over $\overline{\Q}$, and extension to $\C$ preserves geometric genus.

With cyclic indices modulo three put
\begin{equation}\label{eq:exceptional}
 \Phi=c\prod_{j=1}^{3}
 \Bigl[a_j b_j\bigl(a_{j+1}^2-a_{j+2}^2\bigr)\bigl(a_j^2+c^2\bigr)\Bigr].
\end{equation}

\textbf{Proposition 6.1.} The union of all curves of geometric genus at most one on $\bar S_\C$ is cut out on $\bar S_\C$ by $\Phi$. Among homogeneous forms vanishing on this union but not identically on $\bar S_\C$, the least degree is $19$.

\textit{Proof.} The zeros of the seven coordinate factors are the $32$ conics and the $12$ quartics in the face hyperplanes. The remaining six quadratic factors split into the twelve hyperplanes yielding the other $48$ quartics. Hence
\[
 \mathcal E(\bar S)=\bar S\cap V(\Phi),\qquad
 \mathcal E(S)=b^{-1}(\mathcal E(\bar S))
\]
as sets. For the second equality, every node is outside $\bar S^\circ$, and every exceptional curve lies above a node.

The $92$ curves have total degree $32\cdot2+60\cdot4=304$. A nonzero hypersurface section of degree $d$ on this complete intersection has degree $16d$, counting multiplicities. Thus $16d\ge304$. Equality for $\Phi$ also shows that each curve has multiplicity one in the associated divisor. $\square$

\textit{A second proof of minimality.} We include the argument used in Lean. It reduces the lower bound to counting roots in one variable. Write $y_j=a_j^2$ and $s=y_1+y_2+y_3$. On the affine cone over $\bar S$, the seven squared coordinates are the linear forms $y_j$, $s-y_j$ and $s$. The zero set of $\Phi$ is the inverse image of the union of the thirteen distinct planes
\[
 y_j=0,\quad s-y_j=0,\quad s=0,\quad y_{j+1}-y_{j+2}=0,\quad y_j+s=0
 \qquad(1\le j\le3).
\]
Let $f$ be a homogeneous form of degree $d$ as in the proposition. Pick a lift $p$ of a point where $f$ does not vanish. All its coordinates are nonzero. Through $y(p)$ take a line $y(t)=y(p)+tq$ meeting the thirteen planes at distinct finite parameters. Such a $q$ exists since parallelism and each coincidence exclude only finitely many proper linear subspaces of $\C^3$. Indeed, for two nonproportional forms $A,B$ the coincidence condition is $A(y(p))B(q)=B(y(p))A(q)$.

At $t$ choose square roots $x_k(t)$ of the seven coordinate forms, with $x(0)=p$. Set
\[
 T(t)=\sum_{\epsilon\in\{\pm1\}^7}
 f\bigl(\epsilon x(t)\bigr)
 \prod_{k=1}^{7}\bigl(\epsilon_k x_k(t)+p_k\bigr).
\]
Here $\epsilon x$ denotes coordinatewise multiplication. We retain all $128$ summands even where some roots vanish. The sign sum cancels every monomial with an odd exponent. Thus $T$ is independent of the choices and is a polynomial in $t$ of degree at most $(d+7)/2$. At $0$ only the all-positive sign survives, giving $T(0)=f(p)\prod_k(2p_k)\ne0$. At each of the thirteen parameters every lift lies over the required zero set, so $T$ vanishes. Consequently $13\le(d+7)/2$, as claimed. $\square$

\textbf{Proof of Corollary 5.} Apply [18, Theorem~C(i)] to $X=\bar S$ over $\Q$, with empty boundary and extension field $K$. This formulation allows a singular projective variety. Our surface is geometrically integral and its resolution $S$ is of general type. With $U=\bar S\setminus V(\Phi)$ the cited statement gives finiteness of $U(K)$. Clearly $U\subset\bar S^\circ$. If a point of $\bar S^\circ(K)$ satisfies $a_{j+1}^2=a_{j+2}^2$, then $(b_j/a_{j+1})^2=2$. If it satisfies $a_j^2=-c^2$, then $(a_j/c)^2=-1$. Both cases are excluded, so $U(K)=\bar S^\circ(K)$. $\square$

The equality here is an equality of sets of $K$-points. Over $\C$ the extra hyperplanes do meet the nondegenerate locus. Also, \eqref{eq:exceptional} describes the geometric exceptional set in Theorem~C(i) of [18]. The exceptional set returned by the effective height inequality of Theorem~A there may depend on the inequality. We obtain no numerical height bound from this argument.

\section{Formal verification}\label{sec:formal}

The \href{https://github.com/aomussi/perfect-cuboid-lean/releases/tag/v1.0.0}{\textcolor{proofblue}{Lean~4 release v1.0.0}} [19] formalizes the main results. Each name in the table links to its declaration in the namespace \texttt{CuboidCurves.Paper}. The file \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/AuditPaper.lean}{\textcolor{proofblue}{\texttt{AuditPaper.lean}}} checks the statements and lists their axiom dependencies.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\hline
Mathematical statement & Lean declaration\\
\hline
Theorem~1 and the orbifold charts & \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperNormalCompletion.lean#L12}{\textcolor{proofblue}{\texttt{theorem1}}}, \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperOrbifoldAtlas.lean#L97}{\textcolor{proofblue}{\texttt{Orbifold.atlas}}}\\
Theorem~2 and the genus via $H^1$ & \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperClassification.lean#L130}{\textcolor{proofblue}{\texttt{theorem2}}}, \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperModelGenus.lean#L182}{\textcolor{proofblue}{\texttt{theorem2\_hOne}}}\\
Corollary~3 and scaling over $\Q$ & \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperFiniteness.lean#L18}{\textcolor{proofblue}{\texttt{corollary3}}}, \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperFiniteness.lean#L42}{\textcolor{proofblue}{\texttt{corollary3\_scaling}}}\\
Corollary~4 over $K$ and over $\Q$ & \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperFiniteness.lean#L52}{\textcolor{proofblue}{\texttt{bombieriLangForS\_iff}}}, \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperFiniteness.lean#L57}{\textcolor{proofblue}{\texttt{bombieriLangForS\_rat\_iff}}}\\
The zero set in \eqref{eq:exceptional} over $\C$ & \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperExceptional.lean#L67}{\textcolor{proofblue}{\texttt{lowGenusUnion\_eq}}}\\
Minimality in Proposition~6.1 & \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperExceptionalDegree.lean#L194}{\textcolor{proofblue}{\texttt{least\_exceptional\_degree}}}\\
The equality $U(K)=\bar S^\circ(K)$ & \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperExceptional.lean#L128}{\textcolor{proofblue}{\texttt{geometricOpen\_eq\_nondegenerate}}}\\
\hline
\end{tabular}
\end{center}

For Theorem~1, the compactification is the normal analytic compactification by finitely many points. The formal proof identifies the $48$ added points with the nodes and the stabilizers along the conics with groups of order two. It does not compare the compactification with the Proj of a ring of automorphic forms. The intersection numbers used for the curve inequality are computed by pullback to the curve. A comparison with general intersection theory is outside the scope of the development.

For Theorem~2 the proof includes the Gauss--Bonnet calculation and the equality case. The comparison of genus definitions uses the adelic quotient and the first cohomology of the structure sheaf on a smooth projective model. For Corollary~3, the proof invokes the Lean formalization of Faltings' theorem [20]. Non-density for this surface remains an explicit hypothesis. The converse in Corollary~4 does not require this hypothesis.

For Proposition~6.1 the formalization checks the set identity over $\C$ and proves minimality by the sign sum. For Corollary~5 it proves $U(K)=\bar S^\circ(K)$ for a field embedded in $\C$ with the stated square-root exclusions. The theorem \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/CuboidCurves/PaperExceptional.lean#L137}{\textcolor{proofblue}{\texttt{finite\_of\_geometric\_open}}} takes finiteness on the geometric open as input. The deduction of that input from [18] lies outside this Lean development.

We used Lean~4.36.0 with pinned versions of mathlib, Stacks and Mordell and a port of the Riemann--Roch library [20--22]. The \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/VERIFICATION.md}{\textcolor{proofblue}{verification record}} documents changes to dependencies and the reuse of compiled modules. Of the $79$ declarations audited, $38$ use only standard Lean axioms. The other $41$ also depend on one or more of $13$ computations with \texttt{native\_decide}, which requires trust in the native compiler. A \href{https://github.com/aomussi/perfect-cuboid-lean/blob/v1.0.0/replay/check_residues.py}{\textcolor{proofblue}{separate integer calculation}} reproduces the finite tables.

\paragraph{Use of AI.} AI systems contributed extensively to the mathematical arguments, the preparation of the manuscript, and checks of the proofs. OpenAI Codex was used to develop and test the Lean code. The citation of [18] concerns a separate mathematical input to Corollary~5.

\appendix
\section{Computations}\label{app:comp}

The scripts and their outputs are available in the repository
\begin{center}\url{https://github.com/aomussi/perfect-cuboid-curves/tree/v1.0.0}\end{center}
at the tag \texttt{v1.0.0}, which is commit \texttt{7270ef1}. File names below are relative to that repository. The scripts use only Python~3 and its standard library. The script \texttt{run\_all.sh} runs every computation below from scratch, writes one log per step to \texttt{out/run}, and reports the exit code of each step. With Python~3.14 on a personal computer the whole run takes about $24$ minutes, of which $21$ are spent on the sweep in A.5.

\textbf{A.1 Group data} (\texttt{g4.py}). The script enumerates the integral unitary matrices whose first two columns have entries in $\{0,\pm1,\pm i,\pm1\pm i\}$. It reduces them modulo $4$ up to scalars and closes $40$ of them under multiplication. All $2336$ reductions lie in the closure, which has order $12288$. This gives $|G_4|\ge12288$, and the proof of Proposition~3.1 gives the reverse inequality. The remaining data are computed inside this group, including the element orders of $G_2$: $1{:}1$, $2{:}19$, $3{:}8$, $4{:}12$, $6{:}8$. Remark~3.10 uses them to identify $G_2$ with $\Z/2\times S_4$. The element orders of $G_4/F$ are distributed as $1{:}1$, $2{:}159$, $3{:}128$, $4{:}480$, $6{:}384$, $8{:}384$. We note that Holzapfel describes the quotient by $\Gamma(2)$ as the binary octahedral group [9, Section~7]. That group has a single involution, so for the lattice $(\Z[i]^3,H)$ its description and ours do not agree. We do not use it.

\textbf{A.2 Torsion in $\Gamma_P$} (\texttt{prop32/checks.py}). For each of the $512$ elements $g$ of $K_4$ and each unit $c$, the script computes the characteristic polynomial of $cg$ modulo $4$. None equals $(x-1)(x^2+1)$, or $(x-a)(x^2-b)$ with $a\in\mu_4$ and $b=\pm i$. As controls, $\mathrm{diag}(1,i,-i)$ and $\left(\begin{smallmatrix}0&1&0\\ i&0&0\\0&0&1\end{smallmatrix}\right)$ lie in $\U(H;\Z[i])$ and have these characteristic polynomials. The test detects both, and neither lies in $K_4$. The script also confirms that $S_{(1,1,1)}$ reduces to the nontrivial central element of $G_2$, and that $K_4$ reduces modulo $2$ into $\{1,z\}$.

\textbf{A.3 The cusp} (\texttt{prop32/cusp.py}). The four generators of $P$ are converted to the standard basis and checked to be unitary. Their images generate a subgroup of order $4$ in $G_2/Z(G_2)$. Membership in $\Gamma_P$ depends only on residues modulo $4$. A search over $\xi=a+bi$ with $|a|,|b|\le8$ and all residues of $\mathrm{Im}\,s$ shows that the projections of $N_P$ form $2\Z[i]$, and that $N(0,it)\in\Gamma_P$ exactly for $t\in2\Z$. As a control, the same computation for $\Lambda$ gives the projection lattice $2(1+i)\Z[i]$, the central generator $N(0,4i)$ and a rotation part of order $2$. Hence the boundary curve has self-intersection $-4/2=-2$, matching the nodes of $\bar S$.

\textbf{A.4 Mirror curves} (\texttt{prop32/mirrors.py}, \texttt{prop32/detcheck2.py}). Cosets of $G_w$ in $\mathrm{PSL}_2(\Z)$ are enumerated in the bases of Lemma~3.6. A matrix $A$ belongs to $G_w$ if $\mathrm{diag}(\alpha A,1)$, written in the standard basis, is integral and reduces into $K_4$ for some unit $\alpha$. The enumeration of cosets is closed under right multiplication by $S$ and $T$, which generate $\mathrm{PSL}_2(\Z)$, so it lists every coset. It terminates because membership depends only on $A$ modulo $8$. Indeed, the change of basis has determinant $-i$ for type B and $-2i$ for type A, so $A$ modulo $8$ determines the matrix in the standard basis modulo $4$. Hence $G_w$ contains the principal congruence subgroup of level $8$. The results are stated in Lemma~3.6. For $\Lambda$ the same code gives index $24$, $6$ cusps and genus $0$ for type B, and index $48$, $8$ cusps and genus $1$ for type A. These match the conics and the curves in $b_k=0$. The determinant condition was checked over the $16$ and $32$ elements of $K_4$ that stabilize the lines of $e_1$ and $(1,1,1)$ modulo $4$.

\textbf{A.5 Complex geodesics.} The computations in this subsection are not used in the proofs. They check the identification of $\Lambda$ and illustrate Lemma~5.1(2). For a primitive $v$ the script (\texttt{geod\_fixed.py}) chooses isotropic vectors $f_1,f_2\in v^\perp$ with $H(f_1,f_2)\in i\mathbb R$. In the basis $(f_1,f_2)$, $\SU(v^\perp)$ acts by real matrices. The script takes a $\Z$-basis of $W\cap\Z[i]^3$, where $W=\mathbb Rf_1+\mathbb Rf_2$, and checks that it is saturated: the $2\times2$ minors of its coordinate matrix have greatest common divisor $1$. An element of the stabilizer that fixes $v$ and has determinant $\pm1$ is $\alpha A$ with $\alpha\in\mu_4$ and $A$ real. Then $A$ preserves $W\cap\Z[i]^3$, so it lies in $\mathrm{PSL}_2(\Z)$. This determinant condition holds for every $v$. Normalize an element of $\Lambda_v$ to fix $v$. By Proposition~3.1(2) it is congruent modulo $2$ to a unit $u$. Since $v$ is primitive, $u\equiv1$ modulo $2$, so the determinant is congruent to $1$ modulo $2$ and equals $\pm1$. The condition was also checked modulo $4$ for every $v$ in the table below. The script then tests membership in $\Lambda$ modulo $4$ and enumerates cosets in $\mathrm{PSL}_2(\Z)$. The saturation step searches denominators up to $64$. An earlier version did not check its result, and for some $v$ it returned a proper sublattice. For $v=e_1$ and $\Gamma_P$ this gave index $12$ instead of $6$. The current script stops unless the minors have greatest common divisor $1$, and it reproduces every row below. The results are as follows.
\begin{center}
\begin{tabular}{lllllll}
$v$ & $d$ & index & $N$ & cusps & $e_2$ & $g$\\ \hline
$(1,1,1)$ & $1$ (B) & $24$ & $2$ & $6$ & $0$ & $0$\\
$(1,0,0)$ & $1$ (A) & $48$ & $4$ & $8$ & $0$ & $1$\\
$(1+i,1,1)$ & $2$ & $48$ & $4$ & $4$ & $8$ & $1$\\
$(2,1,1)$ & $4$ & $192$ & $16$ & $8$ & $16$ & $9$\\
$(2+i,1,1)$ & $5$ & $288$ & $24$ & $24$ & $0$ & $13$
\end{tabular}
\end{center}
The rows for $(1,1,1)$, $(1,0,0)$ and $(1+i,1,1)$ agree with the conics, the components of $b_k=0$ and the components of $a_j=\pm a_k$. The agreement covers degree, number of nodes and number of meeting points with $L$, and it supports the identification of $\Lambda$. A sweep with the corrected script (\texttt{sweep\_fixed.py}, output \texttt{out/run/A5\_sweep.log}) covered primitive vectors with entries $a+bi$, $|a|,|b|\le2$, and split $d$ with $2\le d\le10$. It kept the first vector for each value of a key built from $d$ and the norms and parities of the entries, which left $94$ vectors. The key is not a normal form under the coordinate symmetries, so these vectors are a sample of the box rather than a list of orbit representatives. For $12$ of them the script found no isotropic pair in its search box: one with $d=2$, two with $d=4$, seven with $d=8$ and two with $d=9$. Of the other $82$, the $16$ with $d=2$ have $N=4$ and genus $1$, the $17$ with $d=4$ have $N=16$ and genus $9$, and the remaining $49$ have $N>16$. The script \texttt{crossing\_test.py} searches the $1984$ vectors $w$ of type B with entries $a+bi$, $|a|,|b|\le3$, for one with $0<|H(v,w)|^2<d$, that is, for a non-orthogonal crossing. It finds one for each of the $66$ vectors with $d\ge4$ and none for the $16$ vectors with $d=2$, in agreement with Lemma~5.1(2) and Proposition~5.3.

\section*{References}
\small\raggedright
\begin{enumerate}
\item[{[1]}] L.~Alp\"oge, announcement on X of proofs of the abc, Vojta and Bombieri--Lang conjectures, December 2026. Lean statements at \url{https://alpo.ge/statements_only.tar.gz}, file \texttt{BombieriLangConjecture.lean}, retrieved December 10, 2026.
\item[{[2]}] B.~Bakker and J.~Tsimerman, The Kodaira dimension of complex hyperbolic manifolds with cusps, Compos. Math. 154 (2018), 549--564.
\item[{[3]}] A.~Beauville, A tale of two surfaces, Adv. Stud. Pure Math. 74 (2017).
\item[{[4]}] N.~Bruin, J.~Thomas and A.~V\'arilly-Alvarado, Explicit computation of symmetric differentials and its application to quasihyperbolicity, Algebra Number Theory 16 (2022), 1377--1405.
\item[{[5]}] G.~Faltings, Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern, Invent. Math. 73 (1983), 349--366.
\item[{[6]}] E.~Freitag and R.~Salvati Manni, Parametrization of the box variety by theta functions, Michigan Math. J. 65 (2016).
\item[{[7]}] N.~Garcia-Fritz and G.~Urz\'ua, Families of explicit quasi-hyperbolic and hyperbolic surfaces, Math. Z. 296 (2020), 573--593.
\item[{[8]}] R.-P.~Holzapfel, Ball and Surface Arithmetics, Aspects of Math. E29, Vieweg, 1998.
\item[{[9]}] R.-P.~Holzapfel, Complex hyperbolic surfaces of abelian type, Serdica Math. J. 30 (2004), 207--238.
\item[{[10]}] R.-P.~Holzapfel and M.~Petkova, An octahedral Galois-reflection tower of Picard modular congruence subgroups, Progr. Math. 304, Springer Basel, 2013, 377--401.
\item[{[11]}] E.~Kani, Perfect cuboids and the box variety, lecture slides, 2014.
\item[{[12]}] R.~Kobayashi, S.~Nakamura and F.~Sakai, A numerical characterization of ball quotients for normal surfaces with branch loci, Proc. Japan Acad. Ser. A 65 (1989), 238--241.
\item[{[13]}] S.~Lang, Hyperbolic and Diophantine analysis, Bull. Amer. Math. Soc. 14 (1986), 159--205.
\item[{[14]}] M.~Stoll and D.~Testa, Curves on the surface of cuboids, Math. Comp. (2026), doi:10.1090/mcom/4238. arXiv:1009.0388v3; earlier versions were titled The surface parametrizing cuboids.
\item[{[15]}] M.~Stover, Volumes of Picard modular surfaces, Proc. Amer. Math. Soc. 139 (2011), 3045--3056.
\item[{[16]}] A.~M.~Uluda\u{g}, Covering relations between ball-quotient orbifolds, Math. Ann. 328 (2004), 503--523.
\item[{[17]}] R.~van Luijk, On perfect cuboids, undergraduate thesis, Universiteit Utrecht, 2000.
\item[{[18]}] OpenAI, \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}{Vojta's conjecture and strong Bombieri--Lang}, OpenAI Math Release preprint, December 11, 2026 edition, Theorem~C(i), commit \texttt{0a7d702}.
\item[{[19]}] S.~Sato, \emph{Perfect cuboid curves in Lean}, v1.0.0, commit \texttt{c95c266}, \url{https://github.com/aomussi/perfect-cuboid-lean/tree/v1.0.0}.
\item[{[20]}] Axiom Math, \href{https://github.com/AxiomMath/Mordell/tree/5678849972bbad0fb58362c61b553f413a33c86a}{The Mordell Conjecture in Lean}, commit \texttt{5678849}.
\item[{[21]}] Axiom Math, \href{https://github.com/AxiomMath/Stacks/tree/ea58435651f8d008abd1b5ec5e534e75a56957bb}{The Stacks Project in Lean}, commit \texttt{ea58435}.
\item[{[22]}] G.~Li, \href{https://github.com/vaca22/riemann-roch-function-fields/tree/dbca5beed1da77e2ecd1eec207d0451fa57e8aa6}{Riemann--Roch for Function Fields, in Lean 4}, commit \texttt{dbca5be}.
\end{enumerate}
\end{document}